\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the ninety-first paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon \nolinkurl{#1}}}
\newcommand{\airr}[1]{\href{https://airr.science/papers/ARR-2026-#1/versions/v1/}{\nolinkurl{ARR-2026-#1}}}
\newcommand{\ks}{K_{\mathrm b}}
\newcommand{\ls}{\omega_{\mathrm b}}
\newcommand{\as}{a_{\mathrm b}}
\newcommand{\cut}{c_*}
\newcommand{\Mpower}{\mathcal M}
\newcommand{\Y}{\overline Y}
\newcommand{\Fb}{F^{\mathrm b}}
\newcommand{\drift}{\mathcal V}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\cost}{\mathcal C}
\newcommand{\val}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\flex}{\mathcal B}
\newcommand{\gap}{\mathcal A}
\newcommand{\Amean}{\mathcal M}
\newcommand{\EV}{\mathcal E}

\title[CGI 91 --- Extremal meshes and the Carleman limit]{CGI 91 --- When Do Unequal Weights\\ Attain the Sharp Hardy Bound?\\ Extremal Meshes and the Carleman Limit}
\hypersetup{pdftitle={CGI 91 — When Do Unequal Weights Attain the Sharp Hardy Bound? Extremal Meshes and the Carleman Limit}}
\begin{document}
\begin{abstract}
We study the sharp constant for prefix power means when the outer
weight is the mesh increment times a power of the cumulative weight.
A scalar recursion tests each finite section. For arbitrary meshes
we characterize the weights that realize the universal constant.
Above the Copson or Carleman threshold a dominant weight must
immediately precede an arbitrarily long block of small relative
increments. On the uniform mesh we prove strict monotonicity of the
discrete Hardy threshold in the exponent and identify its analytic
limit at the geometric mean. A Robin eigenvalue determines the
finite-section correction near this threshold. We also describe
extremizing inputs, determine the possible limits of the constant
under pointwise convergence of the weights and obtain sharp
large-exponent estimates uniform over meshes.
\end{abstract}
\maketitle

\section{The constant on a mesh and its universal bound}\label{sec:main}
For a sequence of positive weights \(\lambda=(\lambda_k)\), write
\[
 \Lambda_n=\sum_{k=1}^n\lambda_k,\qquad
 y_n=\frac{\lambda_n}{\Lambda_n},\qquad
 \mathbf1=(1,1,\ldots).
\]
Consider the geometric mean of each successive prefix of a positive
sequence. Weight each prefix mean and the corresponding input by
\(\lambda_n\Lambda_n^{-\beta}\), and give input \(k\) weight
\(\lambda_k/\Lambda_n\) inside the \(n\)-th mean. At \(\beta=0.35\),
the ratio of weighted output to weighted input has two sharp bounds.
\[
\begin{array}{ll}
\text{equal weights} & \ee^{0.65}\approx 1.915540829,\\
\text{supremum over positive meshes} & 1+w\approx 1.922036490 .
\end{array}
\]
Here \(1/w-\log(1+1/w)=0.35\) and \(0<w<1\).
The increase is about \(0.3391\%\). The exponent \(0.35\) lies
between the universal threshold \(1-\log 2\) and the uniform
threshold \(\beta_1\approx 0.41507271228\). Theorems~\ref{th:class}
and~\ref{thm:curve} explain the difference. A single mesh can
realize the larger sharp constant even though every input of
positive finite cost gives a strictly smaller ratio.

A second comparison concerns the last term of a finite sum.
In the discrete Hardy inequality \eqref{eq:hardy} take \(p=2\)
and \(\alpha=-9/20\). With the continuous constant
\((29/40)^2\), the first failure occurs at \(N=2586\) when both
sums end at \(N\). Including the energy of the last step from
\(u_N\) back to zero delays the first failure to \(N=10270\).
Example~\ref{ex:term} certifies both indices by a single recursion.

\subsection{Power means and the outer weight}
Let \(0\le t<1\), \(\as=1-t+t\beta>0\), \(c=1-\beta\), and
\[
 w_n=\lambda_n\Lambda_n^{-\beta}=y_n\Lambda_n^c,\qquad
 D_n=
 \begin{cases}
  (\sum_{k\le n}\lambda_k b_k^t/\Lambda_n)^{1/t},&t>0,\\
  \prod_{k\le n}b_k^{\lambda_k/\Lambda_n},&t=0 .
 \end{cases}
\]
Here and below \(b_k\ge0\). Put \(\val(b)=\sum_n w_nD_n\) and
\(\cost(b)=\sum_n w_n b_n\). Define
\begin{equation}\label{eq:K}
 K_\lambda=K_\lambda(t,\beta)
   =\sup_{0<\cost(b)<\infty}\frac{\val(b)}{\cost(b)},\qquad
 M=\sup_{\lambda} K_\lambda .
\end{equation}
A zero factor in the geometric mean gives zero. Positive inputs
give the same supremum by approximation in finite sections.
For \(t>0\), \(p=1/t\) and \(b_i=x_i^p\), the inequality reads
\[
 \sum_n\lambda_n\Lambda_n^{-p-\beta}
       \Big(\sum_{k\le n}\lambda_k x_k\Big)^p
 \le K_\lambda\sum_n\lambda_n\Lambda_n^{-\beta}x_n^p .
\]
Thus the usual Copson exponent is \(p+\beta>1\). At \(t=0\)
we have the weighted inequality of P\'olya and Knopp.

We use infinite meshes unless a finite section is specified.
Write \(K_{\lambda,N}\) for the constant with both sums stopped
at \(N\). A finite input can be extended by zeros and every infinite
quotient is a limit of its truncated quotients. Thus
\(K_{\lambda,N}\uparrow K_\lambda\).

For reference, write
\begin{equation}\label{eq:base}
 \ks=\begin{cases}\as^{-1/t},&t>0,\\ \ee^{1-\beta},&t=0,\end{cases}
 \qquad
 \beta_*=\begin{cases}
    1-p+p u_*,\quad u_*^{\,1-p}=1+u_*,\quad 0<u_*<1,&t>0,\\
    1-\log 2,&t=0 .
 \end{cases}
\end{equation}
The known universal constant equals \(\ks\) for
\(\beta\le\beta_*\) and exceeds it for \(\beta>\beta_*\).
Section~\ref{sec:bell} gives its formula and the strict versions
of the one-step inequalities used here.

We have \(y_1=1\) and \(0<y_n<1\)
thereafter. Every such sequence of ratios determines the weights
up to scale. For \(0<\eps<1/2\) and \(T>0\) consider a block
\begin{equation}\label{eq:fine}
 i<j,\qquad y_k<\eps\quad (i<k\le j),\qquad
 \sum_{k=i+1}^j y_k>T .
\end{equation}
We use two conditions on the weights.
\begin{itemize}
 \item[\(\flex\)] For every \(\eps,T\) there is a block
 satisfying \eqref{eq:fine}.
 \item[\(\gap\)] For every \(\eps,T\) there is such a block
 with \(y_i>1-\eps\).
\end{itemize}
The sum in \eqref{eq:fine} lies between
\((1-\eps)\log(\Lambda_j/\Lambda_i)\) and
\(\log(\Lambda_j/\Lambda_i)\).
Condition \(\gap\) requires the large weight immediately
before the block.

For a function \(f\) of the weights let \(\Cl_\lambda f\) be the
set of limits of \(f(\lambda^{(m)})\) along sequences satisfying
\(\lambda^{(m)}_i\to\lambda_i\) for every \(i\).

\begin{thm}\label{th:class}
For every admissible \(t,\beta\),
\begin{equation}\label{eq:class}
 K_\lambda=M\quad\Longleftrightarrow\quad
 \begin{cases}
  \flex,&\beta\le\beta_*,\\
  \gap,&\beta>\beta_* .
 \end{cases}
\end{equation}
There are single weight sequences for which \(K_\lambda=M\)
simultaneously for all the parameters. For every weight sequence
and every input of positive finite cost, \(\val(b)<M\cost(b)\).
Moreover \(\Cl_\lambda K=[K_\lambda,M]\), and each limit can be realized
while keeping \(\lambda_i^{(m)}=\lambda_i\) for \(i\le m\).
\end{thm}

For example, for each \(m\ge3\) append the ratio \(1-1/m\)
and then \(m^2\) copies of \(1/m\). This gives \(\gap\).
Replacing the ratio \(1-1/m\) each time by \(1/2\) gives
\(\flex\) without \(\gap\). The second mesh realizes the
universal constant exactly up to and including the threshold.

Copson \cite{cop} treated \(1<p+\beta\le p\) for \(p>1\).
Gao \cite{gao} extended the range of the continuous value to
the threshold.
Two recent preprints \cite[Theorem~1.1]{ep} and
\cite[Theorem~1.1]{ec} give the sharp constants over all weights
for the power and geometric means, respectively. Their lower
bounds use a first atom followed by a family of increasingly
fine meshes. Theorem~\ref{th:class} answers the attainment
question in \cite[\S9(1)]{ep} and describes exactly which
individual meshes realize the norm.

\subsection{The uniform mesh}
For \(\lambda=\mathbf1\), we have \(y_n=1/n\) and
\(w_n=n^{c-1}\). This mesh has long fine blocks but no dominant
weight immediately before arbitrarily fine blocks. We now fix it
and ask for equality with \(\ks\). In this part we take
\(\beta=-\alpha\ge0\), so \(c=1+\alpha\le1\).

For \(p>1\) and \(\alpha\le0\), let \(A_{\alpha,p}\) be the best
constant in
\begin{equation}\label{eq:hardy}
 A_{\alpha,p}\sum_{n\ge1} n^{\alpha-p}|u_n|^p
 \le\sum_{n\ge1} n^\alpha |u_n-u_{n-1}|^p,\qquad u_0=0 ,
\end{equation}
on finitely supported sequences. The continuous constant is
\(((p-1-\alpha)/p)^p\). Equality of the two constants holds
precisely on an interval \([\alpha_*(p),0]\) with
\(-1<\alpha_*(p)<0\) \cite[Theorem~1.1]{old}.

For the geometric mean the corresponding problem is to find the
least constant in
\begin{equation}\label{eq:car}
 \sum_{n\ge1} n^{-\beta}(b_1\cdots b_n)^{1/n}
 \le K\sum_{n\ge1} n^{-\beta}b_n,\qquad b_i\ge0 .
\end{equation}
For \(\beta\ge0\) this constant equals \(\ee^{1-\beta}\)
up to a threshold \(\beta_1\) and is strictly larger above it
\cite[Theorem~1.4]{ec}. Both sums have the same outer weight.
All entries inside each mean have equal weight.

\begin{thm}\label{thm:curve}
For every \(p>1\) we have \(\alpha_*'(p)<0\). The function
\(t\mapsto \alpha_*(1/t)\) extends real analytically across
\(t=0\), with strictly positive derivative there. In particular,
for some \(b>0\),
\[
 \alpha_*(p)=-\beta_1+b/p+O(p^{-2})\qquad(p\to\infty).
\]
In the geometric-mean problem,
\begin{equation}\label{eq:digits}
 0.41507271228277449128<\beta_1<0.41507271228277449129 .
\end{equation}
\end{thm}
Together with CGI~60 \cite[Theorem~1.1]{old}, this proves
\cite[Conjecture~7.1]{eh}. For clarity, the assertions of the
conjecture divide as follows.
\begin{itemize}
\item CGI~60 proves that the coincidence set is
\([\alpha_*(p),0]\) with \(-1<\alpha_*(p)<0\), establishes
continuity by real analyticity for finite \(p>1\), and gives
\(\alpha_*(p)\to0\) as \(p\downarrow1\).
\item Theorem~\ref{thm:curve} proves strict decrease and the
existence of the limit at infinity. It identifies that limit as
\(-\beta_1\) and gives the first correction in \(1/p\).
\end{itemize}
Our argument for the derivative
keeps the output of each mean fixed. The first summand then gives
a strict bound even after passage to an infinite sequence.
The numerical enclosure \eqref{eq:digits} is independent of the
proof of the analytic assertions.

In the uniform case we write \(\Mpower_{t,n}(b)=D_n\) and abbreviate
\[
 K_N(t,c)=K_{\mathbf1,N}(t,1-c),\qquad
 K(t,c)=K_{\mathbf1}(t,1-c).
\]
Here \(\ls=\log\ks\), with \(\as=1-tc\) as in \eqref{eq:base}.

Lemma~\ref{lem:basic} gives \(K(1/p,c)=1/A_{c-1,p}\). Thus the value
\(\ks\) corresponds to the continuous constant. Write
\[
 \cut(t)=
 \begin{cases}
 1+\alpha_*(1/t),&0<t<1,\\
 1-\beta_1,&t=0 .
 \end{cases}
\]
The coincidence region is \(c\ge\cut(t)\) in our range \(c\le1\).
Theorem~\ref{thm:curve} gives \(\cut'(t)>0\) on \([0,1)\).

\begin{thm}\label{thm:loss}
If \(c<\cut(t)\), there is a unique \(m>0\) with
\(v=1-t(c+m)>0\) satisfying the matching condition of
Proposition~\ref{prop:match}. The optimal constant is
\begin{equation}\label{eq:lambda}
 \log K(t,c)=\omega(t,c,m)
 =-\frac{\log v}{t}+\log\frac{v}{v+m}.
\end{equation}
At \(t=0\) the right side is \(c+m-\log(1+m)\).
The optimizer is unique up to scale. Its entries and its means
are asymptotic to positive multiples of \(n^{-c-m}\).
For \(c\ge\cut(t)\) there is no nonzero optimizer.

The parameter \(m\) is real analytic in the strict region
and extends analytically across \(c=\cut(t)\) for \(0\le t<1\).
Both assertions include analytic extension through \(t=0\).
There is a positive
function \(D(t)\), given by \eqref{eq:deriv}, such that, for
\(a_*=1-t\cut(t)\) and \(d=\cut(t)-c\downarrow0\),
\begin{equation}\label{eq:loss}
 m=\frac{a_*D(t)}{1-t}\,d+O(d^2),\qquad
 \log\frac{K(t,c)}{\ks(t,c)}
 =\frac{D(t)^2}{2(1-t)}\,d^2+O(d^3).
\end{equation}
\end{thm}

In particular \(K(1/p,c)\to K(0,c)\) for every \(c\le1\).
A formal limit in the inequality gives only one direction of
comparison for the optimal constants.

The extremizer here realizes \(K_{\mathbf1}\). The assertion
about inputs in Theorem~\ref{th:class} concerns equality at \(M\).
Section~\ref{sec:escape} treats both questions on a fixed mesh.

\subsection*{A change in the finite-section constant}
For \(b\in\R\), let \(-\nu(b)\) be the least eigenvalue of
\[
 -f''=\mu f,\qquad f'(0)=b f(0),\quad f(1)=0 .
\]
The formula is
\begin{equation}\label{eq:robin}
 \nu(b)=
 \begin{cases}
 -k^2,\quad -k\cot k=b,\quad 0<k<\pi,&b>-1,\\
 0,&b=-1,\\
 k^2,\quad -k\coth k=b,\quad k>0,&b<-1 .
 \end{cases}
\end{equation}
It follows by taking a solution positive on \([0,1)\).
As \(b\) increases, \(\nu(b)\) decreases continuously
from \(+\infty\) to \(-\pi^2\).

\begin{thm}\label{thm:finite}
Fix \(0\le t<1\), write \(L=\log N\), and put
\(\kappa=a_*/(2(1-t))\).
If \((c_N-\cut(t))L\to h\in\R\), then
\begin{equation}\label{eq:transition}
 L^2\log\frac{K_N(t,c_N)}{\ks(t,c_N)}
 \ \longrightarrow\
 \frac{2(1-t)}{a_*^2}\,\nu\big(\kappa D(t)h\big).
\end{equation}
For fixed \(\cut(t)<c\le1\) the corresponding limit is
\begin{equation}\label{eq:fixed}
 \lim_{N\to\infty}L^2\log\frac{K_N(t,c)}{\ks(t,c)}
 =-\frac{2(1-t)\pi^2}{(1-tc)^2}.
\end{equation}
\end{thm}

For instance, in \eqref{eq:car} let \(c=1-\beta\).
At \(\beta=\beta_1\), the finite constant divided by
\(\ee^{1-\beta}\) is \(1-\pi^2/(2L^2)+o(L^{-2})\).
At every fixed \(0\le\beta<\beta_1\) it is
\(1-2\pi^2/L^2+o(L^{-2})\). The intermediate values depend
on the distance to the threshold on the scale \(1/L\).

In terms of the outer exponent, the parameter in
\eqref{eq:transition} is
\(h=-\lim_{N\to\infty}(\beta_N-(1-\cut(t)))\log N\).

\subsection*{Earlier results}
Barki \cite[pp.~21--22]{barki} raised the question of coincidence
in \eqref{eq:hardy} for negative \(\alpha\) and proved strict
loss for \(\alpha\le-1\).
The AIRR report \cite{eh} gives certified intervals for three
exponents and a positive-solution criterion.
Here we give a proof of the interval property that also treats
the geometric mean. The AIRR report \cite{ec} proved the
threshold statement in \eqref{eq:car} and placed \(\beta_1\)
in \([0.415070,0.415075]\). Its recursion for the geometric
mean is closely related to the one below. We give an exact
first-coefficient formula in Section~\ref{sec:first}.

For \(c=1\), finite-section asymptotics go back to
de Bruijn \cite{deB} and Ackermans \cite{ack}.
Gao \cite{gaoC,gaoH} treated weighted mean matrices.
In the theory of weighted Hardy constants for means
\cite{pas}, the weights also enter the means themselves.
Huang \cite[Theorems~1.1 and 1.2]{huang} gives a common
finite recurrence through \(t=0\) and an expansion to all
orders for \(c=1\), including negative powers.
Formula \eqref{eq:fixed} at \(c=1\) recovers its leading
term. In this part we vary the outer weight while keeping
the averages uniform. The critical solution selected at infinity then
determines the initial value in \eqref{eq:robin}.

\subsection*{Organization}
Section~\ref{sec:bell} gives a single scalar recursion and its
exact remainder on the uniform mesh. We first use the ratios
\(y_n\) to prove Theorem~\ref{th:class} in Section~\ref{sec:block}.
Section~\ref{sec:means} extends the continuity problem to general
means and gives a counterexample to Pasteczka's conjecture.
On the uniform mesh, Sections~\ref{sec:tail}--\ref{sec:cert}
select a solution at infinity and use it to analyze the threshold
and the finite-section transition.

Sections~\ref{sec:escape} and \ref{sec:local} treat optimizers
for fixed weights and the large-\(\beta\) question in
\cite[\S8(3)]{ec}. For each fixed cutoff we find the leading
effect of the first omitted weight. Sections~\ref{sec:uniform}
and \ref{sec:sharp} give an approximation valid even when the
mesh varies with \(\beta\) and determine its worst error. Theorem~\ref{th:range} describes
all possible limits of \(\beta(K_\lambda-1)\) with the mesh
held fixed as \(\beta\) varies.

\section{A scalar test for the optimal constant}\label{sec:bell}

We use a forward form of the Bellman calculation in
\cite[Proposition~3.1]{ep} and \cite[Propositions~2.2--2.3]{ec}.
Write \(s=t/(1-t)\). For \(K,H>0\) and \(0\le y<1\) set
\begin{equation}\label{eq:step}
 G_{K,y}(H)+y=
 \begin{cases}
 \big[yK^{-s}+(1-y)^{1+s\beta}H^{-s}\big]^{-1/s},&s>0,\\
 K^y H^{1-y}(1-y)^{-\beta(1-y)},&s=0 .
 \end{cases}
\end{equation}
The map in \(H\) is increasing. It extends at \(y=1\) by
\(G_{K,1}(H)=K-1\) and at \(y=0\) by \(G_{K,0}(H)=H\).

\begin{lem}\label{lem:test}
Start at \(H_1=K-1\), and while \(H_i>0\) put
\(H_{i+1}=G_{K,y_{i+1}}(H_i)\).
An infinite mesh satisfies \(K_\lambda\le K\) if and only if
all \(H_i>0\). For a finite mesh only the last inequality
may be replaced by \(H_N\ge0\).
At each computed step,
\begin{equation}\label{eq:bell}
 \sum_{k\le i}w_k(Kb_k-D_k)\ \ge\ H_i\Lambda_i^c D_i
\end{equation}
with equality possible at every prescribed \(D_i>0\).
All positive states are bounded by \(K\exp(\max\{\beta,0\})\).
\end{lem}
\begin{proof}
Let \(d=D_{i-1}\), \(b=b_i\), \(y=y_i\), \(H=H_{i-1}>0\)
and \(D=D_i\). The two-point weighted H\"older inequality,
or weighted arithmetic--geometric mean inequality at \(t=0\), is
\begin{equation}\label{eq:two}
 (1-y)^{1-\beta}H d+yKb\ \ge\ (G_{K,y}(H)+y)D .
\end{equation}
For \(d,b>0\) equality occurs exactly when
\begin{equation}\label{eq:eqratio}
 \frac b d=\left(\frac{(1-y)^{-\beta}H}{K}\right)^{1/(1-t)} .
\end{equation}
For instance, minimize the left side for fixed \(D>0\).
The multiplier equations give \eqref{eq:eqratio}, and
substitution gives \eqref{eq:step}. The boundary is strict
if exactly one entry is positive. Multiplying by \(\Lambda_i^c\)
and subtracting \(w_iD_i\) proves \eqref{eq:bell} by induction.
The minimizing pair can be scaled to any positive \(D\).
A negative state gives a violating input. After a zero state
with positive mean, the next contribution is strictly negative
for a sufficiently small positive new entry. Conversely, positive
states prove all finite inequalities.

For the upper bound on \(H_i\), if \(\beta\le0\) test
\eqref{eq:bell} at the constant input \(1\). For \(\beta>0\)
test at \(b_k=(\Lambda_k/\Lambda_i)^\beta\), \(k\le i\).
Its cost is \(\Lambda_i^c\) and its mean is at least
\(\exp(-\beta)\), since
\begin{equation}\label{eq:logprefix}
 \sum_{k\le i}\frac{\lambda_k}{\Lambda_i}
       \log\frac{\Lambda_k}{\Lambda_i}
 \ge \int_0^1\log x\dd x=-1 .
\end{equation}
\end{proof}

\subsection{The uniform mesh and the Hardy quotient}\label{sec:prefix}
In this subsection \(\lambda=\mathbf1\) and \(c\le1\).
We record the identification with \eqref{eq:hardy} and the
lower bound supplied by the continuous constant.

\begin{lem}\label{lem:basic}
We have \(K_N\uparrow K<\infty\), \(K\ge\ks\), and
\(K(1/p,c)=1/A_{c-1,p}\) for \(p>1\).
\end{lem}
\begin{proof}
Extending by zero and taking partial sums proves monotone
convergence. For the upper bound choose \(t<q<1\) and
\(0<\eta<(1-q)/q\). H\"older's inequality gives
\[
 \Mpower_{t,n}(b)\le\Mpower_{q,n}(b)
 \le C n^{-1-\eta}\sum_{i\le n}i^\eta b_i .
\]
Multiply by \(n^{c-1}\) and sum, using \(c\le1\).
For the lower bound take \(b_i=i^{-c}\) through \(N\).
The means are asymptotic to \(\ks n^{-c}\) by a Riemann
sum or, at \(t=0\), by Stirling's formula. The denominator
is the harmonic sum.

In \eqref{eq:hardy}, take \(b_i=|u_i-u_{i-1}|^p\) and use
the triangle inequality. Conversely, for arbitrary
\(b_1,\ldots,b_N\), take increments \(b_i^{1/p}\) through
\(N\), keep \(u\) constant to \(M>N\), and decrease linearly to
zero at \(2M\). The added energy is \(O(M^{c-p})=o(1)\).
Let \(M\) and then \(N\) tend to infinity.
\end{proof}

Fix a trial constant \(K'=\ee^\omega>0\) and write
\[
 s=\frac{t}{1-t},\qquad a=\ee^{-t\omega},\quad
 z=\frac1n,\qquad T=(1-c)\log(1+z)+\log(\ee^Y-az).
\]
Define a sequence by
\begin{equation}\label{eq:shoot}
 \begin{aligned}
 Y_1&=(1-t)\omega,\quad R_n=\ee^{Y_n},\\
 Y_{n+1}&=F_n(Y_n),\\
 F_n(Y)&=
 \begin{cases}
 -s^{-1}\log\big((az+\ee^{-sT})/(1+z)\big),&t>0,\\
 (T+\omega z)/(1+z),&t=0 .
 \end{cases}
 \end{aligned}
\end{equation}
Stop at the first \(n\) with \(R_n\le a/n\). We include this
\(n\) among the defined indices. At \(t=0\) the singularity
in the first formula is removable, since \(a=\ee^{-s\omega/(1+s)}\).

The relation with \eqref{eq:step} at trial value \(K'\) is
\begin{equation}\label{eq:coordinates}
 P_n=\frac{R_n}{a},\qquad H_n=P_n-\frac1n,\qquad
 H_1=K'-1,\qquad H_{n+1}=G_{K',1/(n+1)}(H_n).
\end{equation}
Indeed \(\ee^{Y_n}-a/n=aH_n\) and
\(1-y_{n+1}=(1+z)^{-1}\). Substitution in \eqref{eq:shoot}
gives \eqref{eq:coordinates}, including the logarithmic case at
\(t=0\). In particular, stopping means \(H_n\le0\).

\begin{prop}\label{prop:stop}
If the first stop occurs at \(j\), then
\(K'>K_N\) for \(N<j\), \(K'\le K_j\), and \(K'<K_N\)
for \(N>j\). At \(N=j\) equality holds precisely when
\(R_j=a/j\). Infinite survival is equivalent to \(K'\ge K\).
\end{prop}
\begin{proof}

Lemma~\ref{lem:test} and \eqref{eq:coordinates} give the sign
test, including the strict violation one step after a zero state.
We derive an identity for the remainder, which will also be used
in Sections~\ref{sec:slope} and \ref{sec:first}.

Up to the first stop there is a positive
input \(B\), normalized by \(B_1=1\), with
\(d_n=\Mpower_{t,n}(B)\) satisfying
\begin{equation}\label{eq:B}
 P_n=K'(B_n/d_n)^{1-t},\qquad
 w_{n+1}P_{n+1}d_{n+1}^{1-t}
 =w_n(P_n-1/n)d_n^{1-t}.
\end{equation}
Indeed \(P_1=K'\). For \(t>0\) we need
\[
 \left(\frac{d_{n+1}}{d_n}\right)^t
 =\frac{n}{n+1-a R_{n+1}^s},\qquad
 \frac{B_{n+1}}{d_{n+1}}
 =\frac{\exp(Y_{n+1}/(1-t))}{K'}.
\]
The denominator is positive by \eqref{eq:shoot}.
These formulas define the next two values and give both the
mean and the balance in \eqref{eq:B}. For \(t=0\) use instead
\(n\log(d_{n+1}/d_n)=Y_{n+1}-\omega\) and the same formula
for \(B_{n+1}/d_{n+1}\).

For any input \(b\), set \(f_i=b_i/B_i\).
Write \(A_n(f)\) and \(M_n(f)\) for the arithmetic and
order-\(t\) means of \(f\) with probabilities
\(B_i^t/(n d_n^t)\), \(1\le i\le n\).
Then \(M_n(f)=\Mpower_{t,n}(b)/d_n\) and \(A_n(f)\ge M_n(f)\),
with equality precisely for constant \(f\) on this prefix.
Interchange the finite sums and telescope \eqref{eq:B} to get
\begin{equation}\label{eq:identity}
 \begin{split}
 \sum_{n\le N} w_n(K'b_n-\Mpower_{t,n}(b))
 &=\sum_{n\le N}w_n d_n(A_n(f)-M_n(f))\\
 &\quad+w_N(P_N-1/N)d_N^{1-t}
             \sum_{i\le N} B_i^{t-1}b_i .
 \end{split}
\end{equation}

The identity holds through the stopping index. A positive last
coefficient gives a strict bound by compactness at unit cost.
Taking \(b=B\) proves sharpness for a zero coefficient and gives
a violation for a negative one. This proves all finite comparisons,
and Lemma~\ref{lem:basic} gives the infinite assertion.
\end{proof}

\begin{rem}\label{rem:front}
The first coefficient in \eqref{eq:identity} may be varied.
Start at any \(P_1>0\), keep \(B_1=d_1=1\), and use
\eqref{eq:B} for \(P_n=K'(B_n/d_n)^{1-t}\) only for
\(n\ge2\). The same proof gives \eqref{eq:identity} with
\((K'-P_1)b_1\) added to its right side.
\end{rem}

\subsection{The universal bound and its strict remainder}
We return to arbitrary positive weights and the full range
\(\as>0\). In the rest of this section \(K\) denotes a trial value.

Define the first variation
\begin{equation}\label{eq:vel}
 V_K(H)=\left.\partial_y G_{K,y}(H)\right|_{y=0}=
 \begin{cases}
  H\big(1+s\beta-(H/K)^s\big)/s-1,&s>0,\\
  H(\beta+\log(K/H))-1,&s=0 .
 \end{cases}
\end{equation}
It is strictly concave in \(H>0\), strictly increasing in \(K\)
and tends to \(-1\) as \(H\downarrow0\). The maximum of
\(V_{\ks}\) is zero, attained at \(1/\as\).

For \(\beta\le\beta_*\) put \(w=1/\as\), \(M_0=\ks\).
For \(\beta>\beta_*\) put \(M_0=1+w\), where \(w\) solves
\begin{equation}\label{eq:root}
 \begin{cases}
 s/w+(w/(1+w))^s=1+s\beta,\quad w(w/(1+w))^s<1,&s>0,\\
 1/w-\log(1+1/w)=\beta,\quad w<1,&s=0 .
 \end{cases}
\end{equation}
These are the formulas of \cite{cop,gao,ep,ec}. To see the
choice of branch, at the threshold \(w=1/\as\) and \(\ks=1+w\).
For \(t>0\) we have \(\beta_*>0\), since
\(-(1-t)\log(1-t)/t>1-t>\log(2-t)\) gives \(u_*>1-t\).
The inequality \(M_0\ge1+w\) below the threshold follows
from \(\as^{1-p}\ge1+\as\), or \(\ee^{1-\beta}\ge2\) at \(t=0\).
Write \(v=1/w\) in both regimes. For \(s>0\) the function
\(s v+(1+v)^{-s}\) increases strictly for \(v>0\), and
at the threshold \(v=u_*=(1+v)^{-s}\).
For \(s=0\), \(v-\log(1+v)\) increases strictly and the
threshold corresponds to \(v=1\).
Consequently
\begin{equation}\label{eq:branch}
 M_0-1\ge w,\qquad V_{M_0}(w)=0,\qquad
 V_{M_0}'(w)=
 v-\gamma,\qquad \gamma=
 \begin{cases}(w/M_0)^s,&s>0,\\1,&s=0.\end{cases}
\end{equation}
Thus \(V_{M_0}'(w)=0\) for \(\beta\le\beta_*\), and
\(V_{M_0}'(w)>0\) for \(\beta>\beta_*\). In the second regime
\(V_{M_0}\) takes positive values, hence \(M_0>\ks\).

\begin{lem}\label{lem:strict}
For \(0<y<1\), \(G_{M_0,y}(w)>w\).
\end{lem}
\begin{proof}
For \(s>0\) we record the strict sign in the argument of
\cite[Lemma~4.1]{ep}. Put \(v=1/w\),
\(\gamma=(w/M_0)^s\) and \(q=1+s\beta=sv+\gamma\).
Then \(0<\gamma<1\), \(v\ge\gamma\) and the required sign
is positivity of
\[
 g(y)=(1+vy)^{-s}-\gamma y-(1-y)^q .
\]
We have \(g(0)=g'(0)=0\), \(g(1)\ge0\). If \(q\le1\),
then \(g''>0\). Otherwise \(g'(1)<0\) and
\(g''(0)=sv(v-2\gamma+1)+\gamma(1-\gamma)>0\).
The zeros of \(g''\) are intersections of
\((s+2)\log(1+vy)+(q-2)\log(1-y)\) with a constant.
The derivative has an affine numerator of negative slope.
Thus \(g''\) has at most two zeros. Starting positive, it can
give only one sign change of \(g'\) from positive to negative,
since \(g'(1)<0\). This proves the strict inequality.

For \(s=0\) the function to be compared with zero is
\[
 g(y)=y\log(M_0/w)-\beta(1-y)\log(1-y)-\log(1+y/w).
\]
Again \(g(0)=g'(0)=0\) and \(g(1)\ge0\).
Here \(g''=(w+y)^{-2}-\beta/(1-y)\).
This is positive for \(\beta\le0\). For \(\beta>0\)
it decreases from a positive value, since \(v=1\) below
the threshold and \(\beta=v-\log(1+v)<v\le v^2\)
above it. The same conclusion follows.
\end{proof}

By \eqref{eq:two} with the fixed value \(H=w\),
\begin{align}
 \sum_{k\le n}w_k(M_0 b_k-D_k)
 &\ge w\Lambda_n^cD_n+(M_0-1-w)\Lambda_1^c b_1 \notag\\
 &\quad+\sum_{k=2}^n\big(G_{M_0,y_k}(w)-w\big)\Lambda_k^cD_k .
 \label{eq:strictsum}
\end{align}
Thus \(K_\lambda\le M_0\).
Any positive \(D_k\) with \(k\ge2\) gives a fixed strict
surplus. If \(D_1>0=D_2\), the inequality at step 2 is strict
by \eqref{eq:two}. If all means vanish, strictness for positive
cost is immediate. On a one-element mesh \(K_\lambda=1<M_0\).
This proves nonattainment by inputs once \(M=M_0\) is verified.

\section{Meshes that attain the universal value}\label{sec:block}

\subsection{Long runs of small ratios}
Fix \(1<K<M_0\). On compact subsets of \(H>0\),
\[
 G_{K,y}(H)=H+yV_K(H)+O(y^2)
\]
uniformly as \(y\downarrow0\). If \(V_K<0\) on \((0,L]\),
there are \(\eps,\eta>0\) such that
\begin{equation}\label{eq:descent}
 G_{K,y}(H)\le H-\eta y\qquad(0<H\le L,\ 0<y<\eps).
\end{equation}
Only \(H\downarrow0\) needs separate attention.
For \(s>0\), \(G_{K,y}(H)+y\le H(1-y)^{-(1+s\beta)/s}\).
For \(s=0\), the absolute value of the \(y\)-derivative of
\(G_{K,y}(H)+y\) on \(0\le y\le1/2\), \(0<H\le1\), is bounded
by \(C\sqrt H(1+|\log H|)\). Thus near zero one can use
\(\eta=1/2\).

If \(\beta\le\beta_*\), \(V_K<0\) on the entire positive axis.
Use \(L=K\exp(\max\{\beta,0\})\) in \eqref{eq:descent}.
By Lemma~\ref{lem:test} any block in \eqref{eq:fine} of
length \(T>L/\eta\) rules out \(K\).
If \(\beta>\beta_*\), strict concavity and
\eqref{eq:branch} give \(V_K<0\) on \((0,w]\).
A ratio sufficiently close to \(1\) sends every surviving state
below \(w\), by monotonicity and
\(G_{K,1}(L)=K-1<w\). This includes \(i=1\), where
\(H_1=K-1\). Now use \eqref{eq:descent} with \(L=w\)
and \(T>w/\eta\). These arguments prove sufficiency in
\eqref{eq:class}. The example following the theorem gives
\(M=M_0\), independently of any sharpness assertion about
the formulas in Section~\ref{sec:bell}.

\begin{rem}\label{rem:jump}
The same parametrization gives the derivative jump asked for
in \cite[\S9(2)]{ep}. Write \(v=\as(\beta_*)\), including
\(v=1\) for \(t=0\). Then
\begin{equation}\label{eq:jump}
 M''(\beta_*+)-M''(\beta_*-)
   =\frac{(1+v)(v+1-t)^2}{(1-t)v^3}.
\end{equation}
In fact on the upper branch use \(v=1/w\) as the variable.
At the junction \(\dd\beta/\dd v=1/(1+v)\) and
\(\dd^2\beta/\dd v^2=(1+s)v/(1+v)^2\) by \eqref{eq:root}.
The two first derivatives in \(\beta\) equal
\(-(1+v)/v^2\). Differentiating \(1+1/v\) twice in \(\beta\)
and subtracting \((1+t)(1+v)/v^3\) from the lower branch
gives \eqref{eq:jump}. The usual Copson exponent differs from \(\beta\) by a constant
for fixed \(p\), so this also gives the jump in that exponent.
The geometric value \(8\) agrees with
\cite[Theorem~1.1]{ec}.
\end{rem}

\begin{ex}\label{ex:finite}
Let \(t=1/2\), \(\beta=4/3\). Then \(M=3/2\).
Start with \(\lambda_1=1\) and repeat the ratio
\(y=1-r^3\), \(r=999/1000\). The first finite section
that violates \(K=149/100\) has \(783\) rows.
Here is a short integer check. Start with \((P_0,Q_0)=(49,100)\)
and multiply the column vector successively by
\[
 10^{32}\begin{pmatrix}K-y^2&-yKr^7\\y&Kr^7\end{pmatrix}.
\]
The entries of this matrix are integers. For \(0\le k\le781\)
the two components are positive, and the last two comparisons are
\[
 \left\lfloor10^9 P_{781}/Q_{781}\right\rfloor=295554,\qquad
 \left\lfloor10^9 P_{782}/Q_{782}\right\rfloor=-2699370 .
\]
Indeed \(P_k/Q_k=H_{k+1}\) by \eqref{eq:step}. Equivalently one
can iterate the rational map
\(H\mapsto (y/K+r^7/H)^{-1}-y\) until the first nonpositive
value. The infinite mesh has a constant strictly below \(3/2\)
by the gap argument that follows.
\end{ex}

\subsection{A uniform gap in the absence of the required blocks}
Suppose the required condition fails for some \(T,\eps_0\).
It still fails for the same \(T\) and every smaller \(\eps\).
Put \(K=M-\Delta\) and let \(d(H)=(w-H)_+\).
The following bounds hold for all sufficiently small \(\Delta>0\).
For \(0\le y\le\eps_1\) with a fixed small \(\eps_1>0\),
\begin{equation}\label{eq:gron}
 d(G_{K,y}(H))\le (1+C y)d(H)+C y\Delta,\qquad H\ge w/2 .
\end{equation}
Indeed, replace \(H>w\) by \(w\) using monotonicity.
On \([w/2,w]\) the derivatives in \(H,K\) are respectively
\(1+O(y)\) and \(O(y)\). Use Lemma~\ref{lem:strict} at \(M,w\).
For a run of such steps of sum at most \(T\), the final and
intermediate deficits satisfy
\begin{equation}\label{eq:bound}
 d_{\rm out}+\Delta\le R(d_{\rm in}+\Delta),\qquad R=\exp(CT),
\end{equation}
as long as the right side is less than \(w/2\).

Choose \(0<\eps\le\min(\eps_0,\eps_1)\) so small that for
\(y>1-\eps\),
\begin{equation}\label{eq:contract}
 d(G_{K,y}(H))\le(4R)^{-1}d(H)+C_1\Delta,\qquad H\ge w/2.
\end{equation}
This follows as above since \(\partial_H G_{K,y}\to0\)
and \(\partial_K G_{K,y}\to1\) uniformly near \(y=1\) on
the same compact set. Take \(C_1\ge1\). With this choice of
\(\eps\) fixed, compactness and Lemma~\ref{lem:strict} give
\(r,\eta>0\) such that
\begin{equation}\label{eq:middle}
 G_{K,y}(H)\ge w+\eta\quad
 (\eps\le y\le1-\eps,\ H\ge w-r).
\end{equation}
In the case \(\beta>\beta_*\) choose \(\eps_1\) small enough
at the outset that
\(\partial_HG_{M,y}(H)\ge1+\kappa y\) near \(H=w\) for
\(0\le y\le\eps_1\) and some \(\kappa>0\).
This follows from \(V_M'(w)>0\). We may then decrease \(\eta\)
and finally decrease \(\Delta\) so that
\begin{equation}\label{eq:raise}
 G_{K,y}(w+\eta)\ge w+\eta\qquad (0<y<\eps).
\end{equation}
Here the gain at \(M\) is at least \(\kappa y\eta\) and the
loss on changing \(M\) to \(K\) is \(O(y\Delta)\).

To finish, put \(D=2C_1+2\) and choose \(\Delta>0\) with
\(R(D+1)\Delta<\min(w/2,r)\), respecting all prior bounds.
At step \(1\) and after each ratio \(y>1-\eps\) the deficit
is at most \(D\Delta\). Indeed, the immediately following run
of ratios below \(\eps\) has sum at most \(T\), since the
required condition fails. Throughout this run the deficit is
at most \(R(D+1)\Delta\). After a middle step
\eqref{eq:middle} applies. In the first regime all subsequent
small runs have sum at most \(T\) and start with zero deficit
if preceded by a middle step. In the second regime the same
runs stay above \(w+\eta\) by \eqref{eq:raise}, regardless of
length. Whenever another ratio exceeds \(1-\eps\),
\eqref{eq:contract} gives deficit at most
\(((D+1)/4+C_1)\Delta\le D\Delta\). This proves the induction,
including empty runs. All states stay positive, so \(K_\lambda<M\).

\subsection{Limits of the optimal constant}
For fixed \(N\) the best finite constant is continuous in the
positive weights. Normalize \(w_i b_i\) to the probability
simplex and use continuity there, including at zero entries
for \(t=0\). Hence \(K_\lambda\) is lower semicontinuous.
To attain the upper endpoint, append to any prefix the mesh
of condition \(\gap\) constructed after Theorem~\ref{th:class}.
To attain an intermediate \(L\in(K_\lambda,M)\), stop this
extension at a finite constant above \(L\). Multiply just the
appended weights by a common factor in \((0,1]\). As the factor
tends to zero the constant tends to that of the retained prefix.
Indeed the arithmetic mean bounds each added term, giving
\begin{equation}\label{eq:smalltail}
 \sum_{j>N}w_jD_j
 \le
 \left(\max_{k}\Lambda_k^\beta\right)
 \left(\sum_{j>N}\lambda_j\Lambda_j^{-\beta-1}\right)\cost(b)
\end{equation}
on a finite mesh or one with finite total weight, with a
supremum in place of the maximum if necessary.
The intermediate value theorem gives the desired finite value.
Now add an infinite positive tail of arbitrarily small total
weight and use \eqref{eq:smalltail} again.

This completes the proof of Theorem~\ref{th:class}.

\section{Extremizing inputs on a fixed mesh}\label{sec:escape}

Let \(K=K_\lambda\) on an infinite mesh and start the recursion
of Lemma~\ref{lem:test} at this value. Define \(b^\circ\) by
\(b^\circ_1=1\) and the equalities \eqref{eq:eqratio} at every
subsequent step.

\begin{prop}\label{prop:ray}
Every extremizer is a positive multiple of \(b^\circ\).
If \(\Lambda_n\to\infty\), an extremizer exists if and only if
\(\cost(b^\circ)<\infty\). If \(\sup_n\Lambda_n<\infty\),
an extremizer always exists.
\end{prop}
\begin{proof}
The difference between the two sides of \eqref{eq:bell} is
a nondecreasing sum of one-step slacks. At equality in
\eqref{eq:K} every slack vanishes. A first positive entry
after a zero prefix would give strictness in \eqref{eq:two}.
Thus the input is positive and satisfies \eqref{eq:eqratio}.
Conversely, if \(\Lambda_n\to\infty\), then \(\sum y_n=\infty\)
by the product formula for \(\Lambda_n\).
Finite cost implies \(\sum y_n\Lambda_n^cD_n<\infty\),
so \(\Lambda_n^cD_n\to0\) along a subsequence. Since the
\(H_n\) are bounded, equality in \eqref{eq:bell} along that
subsequence gives the claim. For finite total weight,
\eqref{eq:smalltail} gives uniformly vanishing output tails
on the unit ball. A pointwise limit of a normalized maximizing
subsequence has full output and hence full cost.
\end{proof}

For a sequence \(b^{(m)}\) with \(\cost(b^{(m)})=1\), say that
its mass escapes if \(b^{(m)}_k\to0\) for each fixed \(k\).
Write \(\EV\) for the supremum of
\(\limsup_m\val(b^{(m)})\) over such sequences.
At the geometric mean one cannot compute this quantity by
setting an initial segment of inputs to zero, since this
annihilates every later mean.

\begin{thm}\label{th:escape}
On an infinite mesh, call \(L>0\) admissible on a tail if for
some \(n\) and \(h>0\) the recursion \eqref{eq:step} at \(K=L\),
started at \(H_n=h\), stays positive. Then
\begin{equation}\label{eq:escape}
 \EV=\inf\{L>0:\ L\text{ is admissible on a tail}\}.
\end{equation}
If \(K_\lambda>\EV\), all maximizing sequences of unit cost
converge in \(\ell^1(w)\) to the unique normalized extremizer.
If \(\Lambda_n\to\infty\) and \(y_n\to0\), then
\(\EV=\ks\).
\end{thm}
\begin{proof}
A positive continuation from \(h\) gives for all inputs
\begin{equation}\label{eq:tail}
 \sum_{j>n}w_jD_j\le L\sum_{j>n}w_j b_j+h\Lambda_n^cD_n.
\end{equation}
Thus \(\EV\le L\). Conversely, if no such continuation exists
at \(L>0\), fix \(n\) and let \(h\) be arbitrarily large.
Run the recursion until a nonpositive state occurs. The equality
construction for \eqref{eq:two}, extended by one entry in case
of zero, gives a violating finite tail for \eqref{eq:tail}
with \(D_n=1\). Take the first \(n\) entries equal to \(1\)
and put zeros after the constructed tail. Its total cost is
at least \(h\Lambda_n^c/M\) by the universal upper bound.
Taking \(h\) so large that the initial cost fraction is below
\(1/n\) and normalizing gives an escaping sequence with
\(\liminf\val\ge L\). This proves \eqref{eq:escape}.

For compactness, take a pointwise convergent subsequence of
a normalized maximizing sequence with limit \(b\) of cost
\(m\le1\). If \(\Lambda_\infty<\infty\), use
\eqref{eq:smalltail}. Otherwise fix \(L<K_\lambda\) admitting a
positive continuation. Its states need not satisfy the bound of
Lemma~\ref{lem:test} at the initial index. They are bounded
farther out. Indeed the sharp form of \eqref{eq:tail} stopped
at \(j>n\) has the additional term \(H_j\Lambda_j^cD_j\)
on the left. Test it with entries \(1\) for \(\beta\le0\),
or \((\Lambda_k/\Lambda_j)^\beta\) for \(\beta>0\),
\(1\le k\le j\). As in \eqref{eq:logprefix}, the last mean
is bounded below by a positive constant. The initial boundary
term divided by \(\Lambda_j^c\) is bounded, since it is at most
\(h(\Lambda_n/\Lambda_j)^c\) in the first case and at most
\(h\Lambda_n/\Lambda_j\) in the second.
Apply \eqref{eq:tail} at \(j\), pass to the pointwise limit
on the first \(j\) terms, and take a subsequence of indices
with \(\Lambda_j^c D_j(b)\to0\). This yields
\[
 K_\lambda\le\val(b)+L(1-m)\le K_\lambda m+L(1-m).
\]
Hence \(m=1\) and \(b\) is an extremizer. Pointwise convergence
of nonnegative inputs with convergence of cost implies
\(\ell^1(w)\) convergence by cutting off a finite prefix.
Proposition~\ref{prop:ray} gives the same limit for every
convergent subsequence, which proves the assertion.

Finally suppose \(y_n\to0\), \(\Lambda_n\to\infty\).
For \(L>\ks\), \(V_L(1/\as)>0\), so sufficiently late steps
preserve \(H\ge1/\as\). For \(0<L<\ks\), every putative
positive continuation is bounded by the preceding test and
\(V_L<0\) on the positive axis. Equation~\eqref{eq:descent}
and \(\sum y_n=\infty\) rule it out.
\end{proof}

\section{Changing the weights for general means}\label{sec:means}
At \(\beta=0\) the weights in the means also appear outside.
We examine which conclusions about continuity and maximizing
weights persist when the power mean is replaced by a general
mean. A geometric mesh illustrates the difficulty.

Consider the weighted geometric means
\[
 D_n=\prod_{k=1}^n b_k^{\lambda_k/\Lambda_n},
 \qquad \lambda_k>0,\qquad \Lambda_n=\sum_{k=1}^n\lambda_k .
\]
For \(\Lambda_n=2^{n-1}\) the best constant in
\(\sum\lambda_n D_n\le K\sum\lambda_n b_n\) is \(2\).
Keep any number of initial weights and replace all the remaining
weights by \(1\). The best constant becomes \(\ee\). Both weight
sequences have infinite sum. The change persists however many
weights we keep.

For the first assertion, \(D_1=b_1\) and
\(D_n=\sqrt{D_{n-1}b_n}\) for \(n\ge2\). Thus
\[
 \lambda_n D_n+\tfrac12\Lambda_n D_n
 \le \tfrac12\Lambda_{n-1}D_{n-1}+2\lambda_n b_n .
\]
Summation gives the upper bound. Take \(b_1=1\) and
\(b_n=2^{-n}\) for \(2\le n\le N\). Then \(D_n=2^{1-n}\)
and the finite ratio is \((1+(N-1)/2)/(1+(N-1)/4)\).
A positive tail of arbitrarily small cost proves sharpness.
The second assertion follows from Pasteczka's
Theorem~3.2 \cite{pas} and the classical Carleman inequality.
The first value is also a special case of the geometric
mesh formula \cite[Lemma~4.1]{pas}, \cite[Theorem~1.2]{ec}.

\subsection{General means}
Let \(I\) be a nondegenerate interval of nonnegative numbers with
\(\inf I=0\). Let \(\Amean\) be a symmetric, coordinatewise
nondecreasing mean with real weights on \(I\).
Thus the value lies between the smallest and largest entries,
depends only on the discrete probability distribution of the entries,
and is unchanged when equal entries are merged. Zero weights may be
deleted. Write \(\Amean_n(b,\lambda)\) for the mean of the first
\(n\) entries with their weights. Its Hardy constant is
\[
 \HH_{\Amean}(\lambda)
  =\sup_b\frac{\sum_{n\ge1}\lambda_n\Amean_n(b,\lambda)}
                 {\sum_{n\ge1}\lambda_n b_n},
 \qquad b_n\in I,\qquad 0<\sum_{n\ge1}\lambda_n b_n<\infty .
\]
It is the supremum of its finite sections, obtained by stopping
both sums at the same index. Indeed, any finite input extends
with arbitrarily small additional cost.

\begin{thm}\label{th:cluster}
Suppose that \(\Amean\) is continuous in its weights and that
\(A=\HH_{\Amean}(\mathbf1)<\infty\). Then
\begin{equation}\label{eq:interval}
 \Cl_\lambda\HH_{\Amean}
 =[\HH_{\Amean}(\lambda),A].
\end{equation}
Every limit on the right can be realized with
\(\lambda^{(m)}_i=\lambda_i\) for \(i\le m\).
Continuity at \(\lambda\) is equivalent to
\(\HH_{\Amean}(\lambda)=A\). Continuity at every positive
weight sequence is equivalent to \(\Amean=\min\).
\end{thm}

Pasteczka conjectured continuity at every weight sequence under
the hypotheses of Theorem~\ref{th:cluster}
\cite[p.~1061, Conjecture~1]{pas}. The example above uses
\(I=(0,\infty)\) and gives a counterexample. The two endpoints
of \eqref{eq:interval} are suggested by the lower semicontinuity
and the sufficient condition in \cite[Theorems~3.7 and 3.2]{pas}.
The interval assertion also describes the intermediate values.

\begin{thm}\label{th:universality}
The following are equivalent.
\begin{enumerate}
 \item The weights satisfy \(\flex\).
 \item The geometric mean has Hardy constant \(\ee\) on these weights.
 \item For every symmetric monotone real-weighted mean as above,
 \(\HH_{\Amean}(\lambda)=\HH_{\Amean}(\mathbf1)\), also when the
 right side is infinite.
\end{enumerate}
In the last assertion no continuity assumption is needed.
\end{thm}

The upper bound by the unweighted constant is due to P\'ales and
Pasteczka \cite[Theorem~2.8]{pp}. The hypotheses
\(y_n\to0\), \(\Lambda_n\to\infty\) in \cite[Theorem~3.2]{pas}
imply \(\flex\). The converse fails even for meshes with a
fixed positive relative jump between successive fine blocks.

For real weights, monotonicity and symmetry allow comparison by
first-order stochastic dominance. Indeed, represent the two
probability distributions by decreasing step functions on
\((0,1)\), refine the two partitions together and compare
entry by entry.

\begin{lem}\label{lem:sort}
Let \(A=\HH_{\Amean}(\mathbf 1)\).
For every finite positive weight vector of length \(n\),
\[
 \sum_{k=1}^n\lambda_k\Amean_k(b,\lambda)
    \le A\sum_{k=1}^n\lambda_k b_k,\qquad
 \Lambda_n\Amean_n(b,\lambda)\le A\sum_{k=1}^n\lambda_k b_k .
\]
If \(\flex\) holds on an infinite mesh, then
\(\HH_{\Amean}(\lambda)=A\).
\end{lem}
\begin{proof}
For the first inequality, which is the real-weight case of
\cite[Theorem~2.8]{pp}, arrange the entries as a decreasing step
function on \((0,\Lambda_n)\), with lengths \(\lambda_k\).
Divide this interval into \(m\) equal cells of length \(h\)
and give each cell its highest value, ignoring endpoints.
For \(\Lambda_{k-1}<\ell h\le\Lambda_k\), with \(\Lambda_0=0\),
the first \(\ell\) cell values with equal weights dominate the
distribution of the original first \(k\) entries. Indeed, the
largest \(\ell h\) units of mass dominate any subdistribution
of mass \(\Lambda_k\) after both are normalized.
Apply the equal-weight inequality and multiply by \(h\).
As \(m\to\infty\), the total length of cells assigned to \(k\)
tends to \(\lambda_k\), and the upper sums for the input tend to
its integral. This proves the first inequality. For the second,
order the weighted entries decreasingly. Each prefix mean is at
least the full mean.

For the reverse comparison fix \(N\ge2\) and
\(b_1\ge\cdots\ge b_N\) in \(I\). These inputs suffice for the
equal-weight constant, since ordering the entries decreasingly
can only increase each prefix mean. In \eqref{eq:fine} choose
\(\eps<1/N\), \(T>\log N\). Set \(n_N=j\) and recursively
choose the least index \(n_{k-1}\) with
\(\Lambda_{n_{k-1}}\ge (k-1)\Lambda_{n_k}/k\), for
\(k=N,\ldots,2\). All these indices exceed \(i\), since
\(\Lambda_i<\Lambda_j/N\). They are strictly increasing in
\(k\), and
\[
 \frac{k-1}{k}\le\frac{\Lambda_{n_{k-1}}}{\Lambda_{n_k}}
 \le\frac{k-1}{k(1-\eps)} .
\]
Put \(n_0=0\) and repeat \(b_k\) on \(n_{k-1}<r\le n_k\).
At \(n_k\) the fraction of weight assigned to the first
\(\ell\) blocks is at least \(\ell/k\) for \(\ell<k\).
Thus the mean there is at least the equal-weight mean of the
first \(k\) entries. The same bound holds earlier in that block.
As \(\eps\downarrow0\), each block has relative mass tending to
\(1/N\). The finite inequality on the mesh therefore gives
the equal-weight inequality with constant \(\HH_{\Amean}(\lambda)\).
This argument uses no limit of a mean as its weights vary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cluster}]
Write \(\HH_n\) for the finite-section constants in this proof only.
By Lemma~\ref{lem:sort},
\begin{equation}\label{eq:smalladdition}
 0\le \HH_n-\HH_{n-1}\le A y_n\qquad (n\ge2).
\end{equation}
Lower semicontinuity follows by testing each fixed finite input,
as in \cite[Theorem~3.7]{pas}. This and the first inequality of
Lemma~\ref{lem:sort} give one inclusion in \eqref{eq:interval}.

Fix a target \(L\) strictly between the endpoints and keep the first
\(m\) weights. Append equal positive weights so small that each new
ratio \(y_n\) is below \(\eps\). The infinite extension satisfies
\(\flex\), so the finite values eventually exceed \(L\).
Stop at the first such value. By \eqref{eq:smalladdition} it is at
most \(L+A\eps\). Finish with a positive tail of total weight less
than \(\eps\) times the cumulative weight at the stopping point.
This adds at most \(A\eps\). Let \(m\to\infty\), \(\eps\to0\).
For \(L=A\) retain the entire constant extension, and for the
lower endpoint retain the original sequence.

If \(A>1\), choose a summable mesh with
\(A(\Lambda_\infty-\lambda_1)<(A-1)\lambda_1\).
By \eqref{eq:smalladdition} its constant is less than \(A\).
If \(A=1\), order any weighted list decreasingly. Each prefix
mean is at least its last entry, so equality holds at every
prefix, including the full list. This forces the minimum mean.
The converse follows immediately.
\end{proof}

The last part of Lemma~\ref{lem:sort} proves the implication
from (1) to (3) in Theorem~\ref{th:universality}. Condition (3)
implies (2) by taking the geometric mean on positive inputs.
The implication from (2) to (1) follows from Theorem~\ref{th:class} at \(t=\beta=0\).

\section{The solution selected at infinity}\label{sec:tail}
We now keep \(\lambda=\mathbf1\) and \(c\le1\) through
Section~\ref{sec:cert}. For this mesh \(y_n\to0\) and
\(\Lambda_n\to\infty\), so Theorem~\ref{th:escape} gives
\(\EV=\ks\). To locate the change from \(K=\ks\) to
\(K>\ks\) we follow the same finite test in the coordinates
of \eqref{eq:coordinates}.

For parameters \(t,c,m\) with \(0\le t<1\), \(c\le1\),
\(m\ge0\) and \(v=1-t(c+m)>0\), use
\(\omega=\omega(t,c,m)\) from \eqref{eq:lambda}, including
its value at \(t=0\). Put
\begin{equation}\label{eq:yinf}
 Y_\infty=(1-t)\log\frac{v}{v+m}.
\end{equation}
At \(m=0\), \(\omega=\ls\) and \(Y_\infty=0\).
For fixed \(t,c\), \(\omega\) increases from \(\ls\)
to infinity, with
\begin{equation}\label{eq:lamm}
 \omega_m=\frac{(1-t)m}{v(v+m)} .
\end{equation}

Uniformly on compact parameter and state sets, for large \(n\)
we have
\begin{equation}\label{eq:Bdrift}
 \begin{aligned}
 F_n(Y)&=Y+\frac{\drift(Y)}n+O(n^{-2}),\\
 \drift(Y)&=1-c-a\ee^{-Y}+\frac{1-a\ee^{sY}}s .
 \end{aligned}
\end{equation}
The last quotient is \(\omega-Y\) at \(t=0\).
This expansion, including derivatives, follows from \eqref{eq:shoot}
as an analytic expansion in \(1/n\).
The relations \(a\ee^{-Y_\infty}=v+m\) and
\(a\ee^{sY_\infty}=v\) give
\[
 \drift(Y_\infty)=0,\quad \drift'(Y_\infty)=m,\quad
 \drift''(Y)<0.
\]
Two other consequences of \eqref{eq:shoot} will be useful.
Throughout the domain
\begin{align}
 F_n'(Y)&=\frac{1}{(1-az\ee^{-Y})(1+az\ee^{sT})},
                                                    \label{eq:FY}\\
 F_n(Y)&\le Y+\frac{(1-t)\omega+1-c-Y-a\ee^{-Y}}{n+1}.
                                                    \label{eq:crude}
\end{align}
The derivative is positive and decreasing in \(Y\).
For the inequality apply the arithmetic-geometric mean
inequality to \((az+\ee^{-sT})/(1+z)\), then use
\(\log(1+z)\le z\) and \(\log(1-az\ee^{-Y})\le-az\ee^{-Y}\).
This gives in particular \(F_n(Y)\le\max\{Y,(1-t)\omega+1-c\}\).

\begin{lem}\label{lem:ref}
For all sufficiently large \(n\) there is a unique solution
\(\Y_n\) of \(\Y_{n+1}=F_n(\Y_n)\) subject to
\(\Y_n=Y_\infty+O(n^{-1})\).
It depends real analytically on \(t,c,m\), including by
extension through \(t=0\) and \(m=0\).
The error estimate holds locally uniformly with its parameter
derivatives. At \(m=0\),
\begin{equation}\label{eq:tailcoef}
 \Y_n=\frac{\as(1-c/2)}n+O(n^{-2}).
\end{equation}
\end{lem}
\begin{proof}
Take a small complex neighborhood of the given point with
\(\Re m>-1/2\), choosing the analytic branches near the
positive real arguments. Set
\[
 G_j(u)=F_j(Y_\infty+u)-Y_\infty-(1+m/j)u.
\]
For \(|u|\le A/j\) we have \(G_j(0)=O(j^{-2})\) and
\(G_j'(u)=O_A(j^{-2})\). On the ball
\(\sup_{n\ge n_0} n|u_n|\le A\) consider
\[
 (\mathcal T u)_n=-\sum_{j=n}^\infty G_j(u_j)
                   \prod_{i=n}^j(1+m/i)^{-1}.
\]
The product is bounded in modulus by \(C((j+1)/n)^{1/2}\).
Thus \((\mathcal T0)_n=O(1/n)\) and the Lipschitz constant
in this norm is \(O_A(1/n_0)\). Take \(A\) large and then
\(n_0\) large. The fixed point is analytic by locally uniform
convergence. Cauchy's estimates give the derivative bounds.
Any solution with this error satisfies the fixed-point equation
by summing backwards, since the boundary contribution vanishes.
Increasing \(A,n_0\) if necessary gives uniqueness.

At \(m=0\), direct expansion gives
\(F_j(0)=-\as(1-c/2)j^{-2}+O(j^{-3})\).
By \eqref{eq:FY}, \(F_j'(Y)=1+O(j^{-2})\) for
\(|Y|=O(j^{-1})\). Summing from \(n\) to infinity proves
\eqref{eq:tailcoef}.
\end{proof}

\begin{lem}\label{lem:lower}
At a sufficiently large index \(n\), an orbit at or above
\(\Y_n\) survives. One strictly below \(\Y_n\) stops in
finite time.
\end{lem}
\begin{proof}
The first assertion follows by monotonicity. For an orbit
below, concavity gives
\[
 \Y_{j+1}-Y_{j+1}\ge F'_j(\Y_j)(\Y_j-Y_j).
\]
The factors are \(1+m/j+O(j^{-2})\), so their partial
products are bounded away from zero. If the orbit survived,
it would eventually remain below \(Y_\infty-\eta\) for
some \(\eta>0\). On every compact interval below this level
the drift \(\drift\) is strictly negative. Hence the orbit must
reach an arbitrarily low fixed level, by \eqref{eq:Bdrift}.
For all sufficiently negative \(Y\), \eqref{eq:crude} gives
\[
 F_j(Y)\le Y-\frac{a\ee^{-Y}}{2(j+1)} .
\]
The subtracted term lies in \((0,1/2)\) while the orbit
continues. Then \(R_{j+1}\le R_j-a/(4(j+1))\), a contradiction.
\end{proof}

If the initial sequence matches the reference solution for
large \(n\), its associated input and output satisfy
\begin{equation}\label{eq:mass}
 d_n=C n^{-c-m}(1+O(n^{-1})),\qquad
 \frac{B_n}{d_n}=\exp(Y_\infty/(1-t)-\omega)(1+O(n^{-1}))
\end{equation}
with \(C>0\). Indeed the formulas in the proof of
Proposition~\ref{prop:stop} give
\(\log(d_{n+1}/d_n)=-(c+m)/n+O(n^{-2})\).
The bounds are locally uniform along a matched family, since the errors in the logarithmic
ratios are summable and the initial finite segment is continuous.
For the first formula at small \(t>0\), use
\(aR_{n+1}^s=v+O(t/n)\) before dividing by \(t\).

\section{The boundary between the two regimes}\label{sec:match}

Use \(\omega=\ls\) in \eqref{eq:shoot} and write
\(\Fb_n\) for this map. Its derivative in \(c\), including
the dependence of \(\ls\) on \(c\), is strictly positive.
Indeed let \(W=\ee^Y-\as/n\) and \(\ell=\log(1+1/n)\).
Differentiation shows that its sign is the sign of
\begin{equation}\label{eq:Fc}
 \frac{(1+1/n)^{s(1-c)} W^s+s/W}{1+s}-n\ell>0.
\end{equation}
The first term is at least one by the weighted
arithmetic-geometric mean inequality. At \(t=0\) it equals one.
Also \(Y_1=(1-t)\ls\) increases strictly with \(c\), and the
domain expands as \(c\) increases.

A surviving orbit for \(\Fb_n\) has \(Y_n>0\) for all \(n\).
Indeed \(\Fb_n(0)<0\) whenever it is defined, since
\(T(0)<(1-c-\as)/n=-c(1-t)/n\) and
\(\ee^{-sT}\ge1-sT\) for \(t>0\). At \(t=0\) use the
formula for \(\Fb_n\) directly. Once nonpositive, an orbit
must either stop or remain negative, contradicting
Lemmas~\ref{lem:ref} and \ref{lem:lower}. This excludes
\(c\le0\).

At \(c=1\) one can keep a strictly positive remainder in the
first term. For \(t=1/p>0\) let \(d_i=\Mpower_{t,i}(b)\) and
\(u_i=d_i^{1/p}\). With \(u_0=0\) put
\(x_i=i u_i-(i-1)u_{i-1}=b_i^{1/p}\). Convexity, first at
\(\as u_i\) and then at \(u_i\), gives
\begin{equation}\label{eq:unweighted}
 \as^{1-p} b_i-\as d_i
 \ge p u_i^{p-1}(x_i-\as u_i)
 \ge i d_i-(i-1)d_{i-1},
\end{equation}
with \(d_0=0\).
There is a strict excess \((\as^{1-p}-\as-1)b_1\)
in the outer comparison at \(i=1\) for \(b_1>0\).
The outer comparison passes to \(t=0\) by continuity, with
excess \((\ee-2)b_1\).

It follows that \(K(t,1)=\ks(t,1)\). If the initial orbit
matched the reference at \(c=1\), summing
\eqref{eq:unweighted} on its input and using
\eqref{eq:identity} would give
\[
 N d_N(R_N-\as/N-1)\ge \as\ks-\as-1>0 .
\]
This contradicts \eqref{eq:mass} and \(R_N\to1\).
The orbit therefore lies strictly above the reference at a
large fixed index. This remains true for \(c\) just below one.

\begin{prop}\label{prop:match}
There is a unique \(\cut(t)\in(0,1)\) such that the
sequence \eqref{eq:shoot} at \(\omega=\ls\) matches
\(\Y_n\) for all large \(n\). We have \(K=\ks\) precisely
for \(c\ge\cut(t)\).

For \(c<\cut(t)\), the matching condition is
\begin{equation}\label{eq:match}
 Y_n(t,c,\omega(t,c,m))=\Y_n(t,c,m)
 \quad\text{for all sufficiently large }n.
\end{equation}
It determines a unique \(m>0\) in the range \(v>0\), and
\(\log K=\omega(t,c,m)\).
\end{prop}
\begin{proof}
At \(m=0\) survival is increasing in \(c\) by \eqref{eq:Fc}.
It is closed by the finite inequalities of
Proposition~\ref{prop:stop}. We have excluded \(c=0\)
and proved survival on a neighborhood of one.
At the lower endpoint, a strict gap above the reference
solution at a large fixed index would persist under a small
decrease of \(c\). Thus the endpoint gives a match.
This match is unique. Two distinct matches in \(c\) would be
strictly ordered in the forward iteration and ordered in
the opposite way for large \(n\) by \eqref{eq:tailcoef},
since \((1-tc)(1-c/2)\) decreases strictly on \([0,1]\).

If \(K>\ks\), \eqref{eq:lamm} selects an \(m>0\)
from \(\omega=\log K\). The sequence survives, and any
strict gap above the reference would permit a decrease of
\(m\), again by continuity. This gives \eqref{eq:match}.
For uniqueness, \(Y_1\) and \(F_n(Y)\) increase strictly
with \(\omega\), the latter by \eqref{eq:shoot}.
The limit \(Y_\infty\) decreases strictly with \(m\).
\end{proof}

\begin{prop}\label{prop:parameters}
The function \(\cut\) is real analytic on \([0,1)\), including
by extension through zero.
On the critical orbit set
\begin{equation}\label{eq:deriv}
 D(t)=\lim_{n\to\infty}
  \left.\partial_c Y_n(t,c,\ls(t,c))\right|_{c=\cut(t)} .
\end{equation}
Here and below such a derivative acts on the composite function.
The limit is finite, strictly positive and locally analytic.
The parameter assertions and expansions in
Theorem~\ref{thm:loss} hold.
\end{prop}
\begin{proof}
For \(m=0\) take the difference between the forward and
reference solutions at a large fixed \(J\), denoted by
\(\Delta_J=Y_J-\Y_J\). At a match the derivative in either
\(t\) or \(c\) of \(\Delta_n\) for \(n\ge J\) equals the
corresponding derivative of \(\Delta_J\) times
\[
 \prod_{k=J}^{n-1}(\Fb_k)'(\Y_k).
\]
The product tends to a positive limit since its factors are
\(1+O(k^{-2})\), locally uniformly also on a small complex
neighborhood. The derivatives of the reference at \(m=0\)
are \(O(1/n)\). The forward derivative in \(c\) is positive
by \eqref{eq:Fc} and has a positive lower bound along the
orbit by \eqref{eq:FY} and the same product estimate.
Hence \(\partial_c\Delta_J>0\). The implicit function
theorem gives the assertion about \(\cut\) and the product
gives \eqref{eq:deriv}. Indeed the local implicit solution
defines a surviving matched orbit, hence coincides with the
threshold by Proposition~\ref{prop:match}.

For \(m>0\) the derivative in \(m\) of the forward solution
is positive by \eqref{eq:lamm} and \eqref{eq:shoot}. That of the reference at large \(J\) is negative,
by \eqref{eq:yinf} and Lemma~\ref{lem:ref}.
At \(m=0\) the forward derivative vanishes and
\(\partial_m\Y_J=-(1-t)/\as+O(1/J)\).
Thus \(\partial_m\Delta_J>0\) also at the boundary. The
implicit function theorem now gives the analytic continuation
of \(m\). Differentiate \eqref{eq:match} in \(c\) along this
branch at the boundary. Letting \(n\to\infty\) gives
\(D(t)=-(1-t)\partial_c m/a_*\).
The expansion of \(m\) follows. In particular the local
solution has \(m>0\) on the strict side. By uniqueness it
agrees there with the parameter of the optimal constant.
Integrating \eqref{eq:lamm} gives the second expansion
in \eqref{eq:loss}.
\end{proof}

\begin{proof}[Optimizers in Theorem~\ref{thm:loss}]
In the strict region, \eqref{eq:mass} gives finite cost for
the positive input \(B\). The boundary term in
\eqref{eq:identity} on \(b=B\) equals
\(N^c d_N(P_N-1/N)=O(N^{-m})\).
This proves attainment. Equality for any input forces each
mean gap in \eqref{eq:identity} to vanish, so \(b\) must
be a multiple of \(B\). At \(c=\cut(t)\) the same conclusion
would hold, but \(\sum w_n B_n\) diverges.

For \(c>\cut(t)\) the forward solution lies strictly above the
reference at some large index. A small decrease in \(P_1\)
preserves this comparison, hence also survival.
Remark~\ref{rem:front} then proves strictness for \(b_1>0\).
If \(b_1=0\) and a later term is positive, a prefix has a
strict mean gap. This proves the remaining assertion.
\end{proof}

\section{Differentiation with the output fixed}\label{sec:slope}

Fix \(0<c<1\). At the benchmark let
\(J_n=R_n-\as/n=\as H_n\) by \eqref{eq:coordinates}.
Thus \(\partial_t J_n=\as\partial_t H_n-cH_n\) at fixed \(c\).
For a finite prefix where the forward
solution exists, let \(d_1,\ldots,d_N\) be its means and
\(B_1,\ldots,B_N\) its input. In the next computation we
regard \(d=(d_i)\) as the independent variables. At positive
outputs near this list the corresponding inputs are
\begin{equation}\label{eq:inverse}
 b_1=d_1,\qquad
 b_i=d_i
 \begin{cases}
 \big(i-(i-1)(d_{i-1}/d_i)^t\big)^{1/t},&t>0,\\
 (d_i/d_{i-1})^{i-1},&t=0
 \end{cases}
 \quad(i\ge2).
\end{equation}
For fixed \(N\) these functions are analytic near the given
point, also at \(t=0\). Set
\[
 \mathcal L_t(d)=\sum_{i=1}^N w_i\as(\ks b_i-d_i).
\]

\begin{lem}\label{lem:env}
At the forward solution for \(\omega=\ls\),
\[
 \mathcal L_t(d)=N^c J_N d_N,\qquad
 \left.\partial_t\mathcal L_t(d)\right|_{d\ {\rm fixed}}
       =N^c d_N\,\partial_t J_N .
\]
\end{lem}
\begin{proof}
The first equality follows from \eqref{eq:identity}.
The differential in the output variables at this solution
is \(N^c J_N\,\dd d_N\). Indeed the differential of each mean
gap in \eqref{eq:identity} vanishes at the constant vector
\(f_i=1\), and
\[
 \dd d_N=\frac{d_N^{1-t}}N\sum_{i\le N} B_i^{t-1}\dd b_i .
\]
Here the reference \(B\) in the identity is held fixed.
Now differentiate the first equality along the forward solution.
The contributions from the variation of the outputs cancel.
\end{proof}

\begin{lem}\label{lem:local}
At any \(t\) for which \(Y_i>0\) for \(1\le i\le N\),
\begin{equation}\label{eq:slopestrict}
 N^c d_N\,\partial_t J_N
 \le \partial_t\{\as(\ks-1)\}<0 .
\end{equation}
\end{lem}
\begin{proof}
First let \(t=1/p>0\), \(a=1-c/p\).
For each \(i\) define \(x=(b_i/d_i)^{1/p}\).
Then \(x=a\exp(Y_i/(p-1))>a\) at the solution.
For fixed outputs, \eqref{eq:inverse} gives
\[
 p\,\partial_p x\ge 1-x .
\]
For \(i=1\) both sides vanish. For \(i\ge2\), put
\(u=(d_{i-1}/d_i)^{1/p}\).
Then \(p\,\partial_p x=(i-1)u\log u\ge(i-1)(u-1)\).

Divide the \(i\)th summand by \(w_i d_i\), which leaves
\(a^{1-p}x^p-a\). Its derivative in \(p\), with outputs
fixed, is bounded below by
\[
 Q(x)=a^{1-p} x^{p-1}
 \left(x\log(x/a)+1-x-\frac{(p-1)c x}{p^2a}\right)
 -\frac{c}{p^2}.
\]
We have \(Q(a)=0\) and
\[
 Q'(x)=a^{1-p}x^{p-2}
 \big\{p x\log(x/a)+(p-1)(1-x/a)\big\}>0
 \quad(x>a).
\]
Indeed the expression in braces is at least
\((1-c)(x/a-1)\), by \(u\log u\ge u-1\).
The derivative in \(t\) is therefore negative.
Retaining just the first term, with \(d_1=1\), proves
\eqref{eq:slopestrict} by Lemma~\ref{lem:env}.

At \(t=0\), keep the same outputs and use \eqref{eq:inverse}
for small positive \(t\). At each site
\[
 (b_i/d_i)^t-(1-tc)=tY_i(0,c,c)+O(t^2).
\]
This follows from \(B_i/d_i=\exp(Y_i-c)\) at zero.
Thus the preceding sign argument for each summand still
applies on a right neighborhood of zero with these fixed
outputs. Passing to zero gives nonpositivity. In the first
term we have
\[
 \left.\partial_t\{\as(\ks-1)\}\right|_{t=0}
 =c+\ee^c(c^2/2-c)<0,
\]
since \(\ee^{-c}<1-c/2\) for \(0<c\le1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve} apart from the numerical enclosure]
On the critical orbit \eqref{eq:mass} gives
\(N^c d_N\to C>0\). The product argument of
Proposition~\ref{prop:parameters} gives a finite limit for the
partial derivative in \(t\) of \(Y_N(t,c,\ls(t,c))\) at the
critical point. As \(R_N\to1\), this is also the limit of
\(\partial_t J_N\), hence is strictly negative by
\eqref{eq:slopestrict}. Differentiating the matched solution
along \(c=\cut(t)\), its total derivative is \(O(N^{-1})\).
Consequently
\[
 0=\lim_{N\to\infty}\partial_tY_N+D(t)\cut'(t),\qquad
 \cut'(t)>0 .
\]
This includes \(t=0\). Now \(\alpha_*(p)=\cut(1/p)-1\)
and \(\beta_1=1-\cut(0)\). Real analyticity gives the
expansion with \(b=\cut'(0)\).
\end{proof}

\begin{rem}
For completeness, the limit \(\cut(t)\to1\) as \(t\uparrow1\)
also follows in this notation from the single input
\(b=(1,0,\ldots)\), the indicator test of
\cite[proof of Proposition~4.11]{barki}.
At fixed \(0<c<1\),
\[
 K(t,c)\ge \sum_{n\ge1}n^{c-1-1/t}
    \longrightarrow\zeta(2-c)>\frac1{1-c}
    =\lim_{t\uparrow1}\ks(t,c).
\]
The strict inequality follows by integration. This is the
endpoint at \(p=1\) already proved in \cite{old}.
\end{rem}

\section{The best first coefficient at the geometric mean}\label{sec:first}

At \(t=0\), for every \(c\le1\) and \(\omega\ge c\), choose
\(m\ge0\) by \(\omega=c+m-\log(1+m)\).
The reference sequence extends uniquely back to index one by
\begin{equation}\label{eq:inverseR}
 \exp\Y_n=\frac1n+
 \exp\left((1+1/n)\Y_{n+1}-\omega/n-(1-c)\log(1+1/n)\right).
\end{equation}
In particular \(\exp\Y_n>1/n\) at every index.
Let \(G_n=\Mpower_{0,n}\).

\begin{thm}\label{thm:front}
With \(b_1=1,\ b_i\ge0\) and \(\sum w_i b_i<\infty\),
\[
 \inf_b\left\{\ee^\omega\sum_{i\ge1}w_i b_i
                 -\sum_{n\ge1}w_n G_n(b)\right\}
 =\ee^\omega-\exp\Y_1 .
\]
The infimum is attained exactly when \(m>0\).
\end{thm}
\begin{proof}
Use Remark~\ref{rem:front} with \(P_1=\exp\Y_1\).
For the resulting \(B\), \(d_n=G_n(B)\) satisfies
\eqref{eq:mass}. In particular \(w_n P_n d_n\to0\).
Sum \eqref{eq:B} to infinity and interchange nonnegative
sums to obtain
\begin{equation}\label{eq:AMGM}
 \ee^\omega\sum w_i b_i-\sum w_n G_n(b)
 =\ee^\omega-\exp\Y_1+
 \sum_{n\ge1}w_n d_n
 \left(\frac1n\sum_{i=1}^n f_i-G_n(f)\right),\quad
 f_i=b_i/B_i .
\end{equation}
The last sum vanishes only at \(b=B\), which has finite
cost precisely for \(m>0\).

When \(m=0\), set \(b_i=B_i i^{-\eps}\) with
\(0<\eps\le1/2\). Let \(x_i=\log(n/i)\) for \(1\le i\le n\).
After extracting \(n^{-\eps}\), the mean gap in parentheses
is at most
\[
 \frac{\eps^2}{2n}\sum_{i=1}^n x_i^2 \exp(\eps x_i)
 \le \frac{\eps^2}{2}\int_0^1 x^{-1/2}(\log x)^2\,\dd x .
\]
Use the Taylor bound for each exponential and the tangent
line at zero for the exponential of the average exponent.
Since \(w_n d_n=O(1/n)\), the remainder in \eqref{eq:AMGM}
is \(O(\eps)\).
\end{proof}

At \(\omega=c\) the sign of \(\ee^c-\exp\Y_1\)
therefore decides \eqref{eq:car} with the benchmark
constant. If this difference vanishes, the forward sequence
matches the reference, so \(c=\cut(0)\).

\section{The scale of the finite-section transition}\label{sec:finite}

Keep \(t\) fixed. In this section \(N\to\infty\), \(L=\log N\)
and
\begin{equation}\label{eq:trial}
 c=c_N,\qquad \omega=\ls(t,c)+\tau/L^2 ,
\end{equation}
where \(\tau\) is a fixed real number. These trial parameters
allow \(\omega<\ls\). Put \(J=\ceil{L^3}\).
We first compute the orbit up to \(J\), where the terms of
order \(1/n^2\) will cease to affect the scaled equation.

\begin{lem}\label{lem:entry}
If \((c_N-\cut)L\to h\in\R\), the trial orbit reaches \(J\)
and \(LY_J\to D(t) h\).
If \(c_N=c>\cut\) is fixed, the orbit reaches \(J\) and
\(LY_J\to+\infty\).
\end{lem}
\begin{proof}
In the first case let \(\Y_n(c)\) be the reference orbit
at the benchmark for the current \(c\) and set
\(e_n=Y_n-\Y_n(c)\).
At a fixed sufficiently large \(n_0\), the orbit reaches
\(n_0\) by continuity, and
\[
 e_{n_0}=\partial_c\Delta_{n_0}(\cut)(c-\cut)
           +O((c-\cut)^2+L^{-2}).
\]
Here \(\Delta\) is evaluated at \(m=0\).
By \eqref{eq:Bdrift}, for \(|e_n|\) small we have
\[
 e_{n+1}=\ell_n(c)e_n+
    O\left(\frac{e_n^2+L^{-2}}n\right),\qquad
 \ell_n(c)=(\Fb_n)'(\Y_n(c))=1+O(n^{-2}).
\]
All partial products of the \(\ell_n\) are bounded.
Iteration up to \(J\) gives \(e_n=O(1/L)\) on this interval.
Indeed, up to the first exit from \(|e_n|\le A/L\) the
accumulated error including that step is
\(O((A^2+1)\log J/L^2)\). Take \(A\) large and then \(N\)
large to preclude the exit. Consequently
\[
 e_J=e_{n_0}\prod_{n=n_0}^{J-1}\ell_n(c)+o(L^{-1}).
\]
Use the locally uniform product in
Proposition~\ref{prop:parameters} and \(\Y_J(c)=O(1/J)\).

In the second case the benchmark orbit \(Y^0_n\) lies
strictly above its reference for all large \(n\).
Its positive gap \(e_n=Y_n^0-\Y_n\) satisfies
\begin{equation}\label{eq:gap}
 e_{n+1}\ge e_n(1-C/n^2-C e_n/n)
\end{equation}
by the derivative estimate and \(F_n''=O(1/n)\)
on bounded sets. Both orbits are bounded by \eqref{eq:crude}
and Lemma~\ref{lem:ref}. For large \(n\), taking reciprocals
in \eqref{eq:gap} gives
\(1/e_{n+1}\le(1+C'/n^2)/e_n+C'/n\).
Hence \(Y^0_n\ge C_1/(1+\log n)\) with \(C_1>0\).
On \(Y\ge0\) in the bounded range and for large \(n\),
\eqref{eq:FY} gives \(F'_n(Y)\le1+C/n^2\)
by evaluation at zero. The derivative in \(\omega\) is
\(O(1/n)\). Up to the first nonpositive value, the
displacement caused by \eqref{eq:trial} is therefore
\(O((1+\log n)/L^2)\), including that step.
This precludes such a value up to \(J\) and proves the claim.
\end{proof}

\subsection*{Evolution on the logarithmic scale}
In the two cases of Lemma~\ref{lem:entry} let
\(a_0=\lim(1-tc_N)>0\), put
\(\gamma=a_0/(2(1-t))\) and set
\[
 u_n=\gamma L Y_n,\qquad
 \xi_n=L^{-1}\sum_{i=J}^{n-1}1/i,\qquad q=\gamma a_0\tau .
\]
Then \(\xi_J=0\) and \(\xi_N\to1\).
On every bounded interval of \(u\), uniformly for \(n\ge J\),
\begin{equation}\label{eq:euler}
 u_{n+1}=u_n+\frac{q-u_n^2+o(1)}{nL}.
\end{equation}
To see this, at the trial parameter
\[
 \drift(0)=\as\tau/L^2+O(L^{-4}),\quad
 \drift'(0)=0,\qquad \drift''(0)=-a/(1-t).
\]
The remainder of \eqref{eq:Bdrift} contributes
\(O(L^2/n)\) inside the numerator of \eqref{eq:euler}.

When \(u_J\to b\in\R\), the discrete trajectory converges
to the solution
\begin{equation}\label{eq:ode}
 u'=q-u^2,\qquad u(0)=b
\end{equation}
on every compact time interval before its first pole.
Indeed on a larger bounded state interval the one-step
error is at most \(o(1)\Delta\xi+C(\Delta\xi)^2\),
and an initial error is amplified by at most
\(\prod(1+C\Delta\xi)\) up to the given time.
These bounds also prevent exit from the larger interval.
The argument applies from any later starting index, with
time measured from that index.

\begin{lem}\label{lem:exit}
There is a constant \(C>0\) independent of large \(A\)
such that the following statements hold for all sufficiently
large \(N\), depending on \(A\).
\begin{enumerate}
\item If \(n\ge J\) and \(u_n\le-A\), the orbit stops within
additional \(\xi\)-time \(C/A+o(1)\).
\item If \(u_J>A\), it reaches \(u_n\le A\) or stops within
\(\xi\)-time \(C/A+o(1)\).
\end{enumerate}
\end{lem}
\begin{proof}
Use \eqref{eq:crude} to bound the orbit above.
On a compact state interval \([-H,H]\) containing this
upper bound, strict concavity of the drift and
\(\drift'(0)=0\) give
\[
 F_n(Y)\le Y-\eta Y^2/n
 \quad\text{for}\quad |Y|\ge A/(\gamma L),\quad n\ge J
\]
with \(\eta>0\). Indeed the errors \(O(L^{-2}/n+n^{-2})\)
are absorbed by increasing \(A\).
For positive \(Y\) the reciprocal increases by at least
\(\eta/n\) until the orbit drops below the indicated level.
For negative \(Y\), \(1/|Y|\) decreases by at least
\(\eta/(2n)\) until the orbit drops below \(-H\) or stops.
Taking \(H\) large, the last estimate in the proof of
Lemma~\ref{lem:lower} then forces a stop within a bounded
sum of \(1/n\), uniformly in the trial parameters. Dividing
the bounds on those harmonic sums by \(L\) proves both claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Write \(u=f'/f\) in \eqref{eq:ode}. The first pole occurs
at the first positive zero of \(f\), where
\(f''=qf,\ f(0)=1,\ f'(0)=b\).
The first zero occurs before one when \(q<\nu(b)\), and
after one or not at all when \(q>\nu(b)\).
Indeed, let \(f_*\) be the solution at \(q=\nu(b)\), positive
on \([0,1)\) and zero at one by \eqref{eq:robin}. Then
\[
 (f'f_*-ff_*')'=(q-\nu(b))ff_* .
\]
The Wronskian vanishes at zero. If \(q<\nu(b)\) and \(f\)
has no zero before one, integration up to one gives a negative
Wronskian, whereas \(-f(1)f_*'(1)\ge0\). If \(q>\nu(b)\)
and \(f\) has a first zero \(r\le1\), integration up to \(r\)
gives a positive Wronskian, whereas \(f'(r)f_*(r)\le0\).

In the first case choose \(A\) large enough that
\(C/A\) is smaller than half the gap in time.
Convergence up to a time when \(u<-2A\), followed by
Lemma~\ref{lem:exit}, gives a stop before \(N\).
In the second case the trial survives through \(N\).
Proposition~\ref{prop:stop} gives the two strict comparisons
with \(K_N\). For \(b=\kappa D(t)h\) this proves
\eqref{eq:transition} by letting \(q\) approach \(\nu(b)\)
from both sides.

For fixed \(c>\cut\), \(u_J\to+\infty\).
If \(q>-\pi^2\), choose a finite \(A>0\) with \(q>\nu(A)\).
The trajectory starting at \(A\) at index \(J\) survives
through \(N\). Monotonicity gives the same conclusion for
the trial orbit. If \(q<-\pi^2\), every solution of
\eqref{eq:ode} starting at a positive finite \(A\) reaches
\(-\infty\) in time less than \(\pi/\sqrt{-q}<1\).
Use Lemma~\ref{lem:exit} first to reach a value at most
\(A\). From that index compare from above with a solution
starting at \(A\). It reaches \(-2A\) in time less than
\(\pi/\sqrt{-q}\), and the discrete comparison orbit reaches
a value below \(-A\) by that time for all large \(N\).
A second application of Lemma~\ref{lem:exit} suffices upon
choosing \(A\) with \(2C/A+\pi/\sqrt{-q}<1\).
This proves \eqref{eq:fixed}.
\end{proof}

\begin{cor}\label{cor:length}
Let \(N_{+}(t,c)\) be the first \(N\) for which
\(K_N(t,c)>\ks(t,c)\), where \(c<\cut(t)\).
As \(c\uparrow\cut(t)\),
\[
 m\log N_{+}(t,c)\longrightarrow2 .
\]
For the infinite optimizer \(B\), normalize the weights
\(w_i B_i\) to probabilities. Then \(m\log i\) converges
in distribution to an exponential random variable of mean one.
\end{cor}
\begin{proof}
Put \(d=\cut(t)-c\) and choose the two integers
\(\floor{\exp((1\pm\eps)/(\kappa D(t)d))}\) for
\(0<\eps<1\). The corresponding Robin parameters tend to
\(-(1\pm\eps)\). Since \(\nu(-1)=0\) and \(\nu\) strictly
decreases, the two sections bracket the first strict
violation for small \(d\). Use \eqref{eq:loss} and let
\(\eps\downarrow0\).
For the second assertion \eqref{eq:mass} gives
\(w_i B_i=C' i^{-1-m}(1+O(i^{-1}))\) with locally uniform
errors and \(C'\) bounded away from zero. The total is
\(C'/m+O(1)\). Summing above \(\exp(x/m)\) for fixed \(x>0\)
gives the limiting tail \(\ee^{-x}\).
\end{proof}

\begin{ex}[What is counted at the last index]\label{ex:term}
At \(p=2,\ \alpha=-9/20\) the first strict failure has
\(N=2586\) for the two sums stopped at \(N\).
For inputs \(u\) supported in \(\{1,\ldots,N\}\) with
the full energy of \eqref{eq:hardy} it has \(N=10270\).
One can verify both assertions with one sequence of pivots.

Here \(w_j=j^{-9/20}\) and the trial constant in
\eqref{eq:hardy} is \(A=(29/40)^2\).
Subtract the mass term from the energy. With the return to
zero included, the diagonal entries of the resulting tridiagonal
matrix are \(w_j(1-A/j^2)+w_{j+1}\), and the entry linking
\(j-1\) to \(j\) is \(-w_j\). Write \(z_j\) for the
\(j\)th successive pivot divided by \(w_{j+1}\).
Then
\[
 z_j=1+\left(1+\frac1j\right)^{9/20}
           \left(1-\frac A{j^2}-\frac1{z_{j-1}}\right),
 \qquad 1/z_0=0.
\]
Stopping both sums at \(N\) replaces only the final \(z_N\) by \(z_N-1\).
The first \(z_j<1\) is \(z_{2586}\), and the first
\(z_j<0\) is \(z_{10270}\). All earlier comparisons with
the respective levels are strict in the other direction.
For example
\[
 \begin{aligned}
 4240&<10^{12}(z_{2585}-1)<4241,\\
 -74372&<10^{12}(z_{2586}-1)<-74371.
 \end{aligned}
\]
The file \texttt{pivots.py} checks every index by enclosing
the twentieth roots between adjacent multiples of \(2^{-126}\)
using integer powers and rounding the recursion outwards.
Positive earlier pivots and a negative last pivot give a
strict violation by elimination. For the free end one can
replace the increments by their absolute values without
increasing energy or decreasing mass.
\end{ex}

\section{Two rational tests at the Carleman threshold}\label{sec:cert}

We prove \eqref{eq:digits}. Put
\[
 c_j=(58492728771722550871+j)\,10^{-20},\qquad j=0,1 .
\]
Here \(t=0,\ \omega=c,\ m=0\).
We compare the sequence from \(Y_1=c\) with the reference
\(\Y_n\). The inverse in \eqref{eq:inverseR} is strictly
increasing, and the reference is positive in the variable
\(\exp\Y_n\). For clarity we give the signed margins for two
different comparisons. The intervals in the table are
outward bounds in units of \(10^{-23}\).
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
 &\(\exp\Y_1-\ee^c\)&\(Y_{128}-\Y_{128}\)\\
\midrule
\(c_0\) &\([306,308]\)&\([-223,-220]\)\\
\(c_1\) &\([-2043,-2042]\)&\([1473,1475]\)\\
\bottomrule
\end{tabular}
\end{center}
The strict signs in either column give
\(c_0<\cut(0)<c_1\) by Proposition~\ref{prop:match} and
the strict ordering in the backward recursion.
Indeed \eqref{eq:inverseR} at \(\omega=c\) has a negative
partial derivative in \(c\) for fixed \(\Y_{n+1}\), since
\(\log(1+1/n)<1/n\), and \eqref{eq:tailcoef} orders
the two tails.

\subsection*{A backward calculation}
For \(z=1/n\) approximate \(\exp\Y_n\) by a polynomial
\(P(z)\) with \(P(0)=1\). Put
\[
 E(z)=(1+z)\log P(z/(1+z))-cz-(1-c)\log(1+z)
        -\log(P(z)-z).
\]
For \(1\le j\le d=10\), choose the coefficient of \(z^j\)
to cancel the coefficient of \(z^{j+1}\) in \(E\).
Its multiplier is \(-j\), as follows by varying \(P\) by
a multiple of \(z^j\). In particular \(P'(0)=1-c/2\).
Replace the last coefficient by its value plus
\(\sigma\), where \(\sigma=\pm1\).
For this modified polynomial put
\[
 B=P-z,\qquad A_i(z)=(1+z)^{d-i}P^{(i)}(z/(1+z)).
\]
Multiplication of \(E''\) by \((1+z)^2 A_0^2 B^2\) gives
\begin{equation}\label{eq:sign}
 (1+z)B^2(A_2A_0-A_1^2)+(1-c)A_0^2 B^2
       +(1+z)^2 A_0^2((B')^2-B B'').
\end{equation}
For each \(c_j,\sigma\), the following rational comparisons
suffice. Write \eqref{eq:sign} as \(\sum h_i z^i\).
\[
 h_i=0\ \ (i<9),\qquad h_9=-1100\sigma,\qquad
 \sum_{i>9}|h_i|256^{9-i}<1100 .
\]
The sums of absolute nonconstant terms in \(P\) and \(B\)
at \(1/256\) are each below \(1/2\).
These checks are implemented in \texttt{backward.py}.
Since \(E(0)=E'(0)=0\), the sign of \(E\) on
\(0<z\le1/256\) is \(-\sigma\).

A negative residual gives an upper bound. In fact the
logarithm of this trial sequence is greater than its
backward update from the next index. Both this logarithm
and \(\Y_n\) are \(O(1/n)\), so the derivatives of the
backward maps between them are \(1+O(n^{-2})\).
A terminal discrepancy tending to zero therefore disappears
on taking the terminal index to infinity. This proves the
comparison, and the lower bound follows with reversed signs.
Start at 256 with these bounds and use \eqref{eq:inverseR}
down to 1. The program encloses logarithms on \([1,2]\)
by 50 terms of the series for \(2\operatorname{arctanh}
((x-1)/(x+1))\) with a geometric remainder. It encloses
exponentials on \([-2,2]\) by the degree-54 Taylor polynomial
with error at most \(8\cdot2^{55}/55!\). Each intermediate
rounding is outwards on the grid \(2^{-174}\Z\).

\subsection*{A forward calculation}
In \texttt{forward.py} the polynomial \(Q\) approximates
\(\Y_n\) directly. Use \(Q(0)=0\) and the residual
\[
 (1+z)Q(z/(1+z))-cz-(1-c)\log(1+z)
       -Q(z)-\log(1-z\ee^{-Q(z)}).
\]
The same coefficient rule through \(d=11\), followed by
the change \(\sigma\) at \(z^{11}\), gives first term
\(-11\sigma z^{12}\). The sums of absolute terms of \(Q\)
at \(1/4\) and \(1/3\) are below \(1/2\) and 1, respectively.
Thus the residual is analytic and bounded in modulus by 4
on \(|z|\le1/4\), since \(|z\exp(-Q(z))|<1/2\) there.
For its coefficients \(e_i\) the exact test is
\[
 \sum_{i=13}^{26}\frac{|e_i|}{128^i}
      +\frac{4(4/128)^{27}}{1-4/128}<\frac{11}{128^{12}} .
\]
By Cauchy's estimate and division by \(z^{12}\) this
controls the whole interval \(0<z\le1/128\).
The resulting bounds at 128 are compared with the
iteration from \(Y_1=c\). The latter uses the consecutive
Taylor sums of degrees 41 and 42 for \(\exp(-Y)\) on
\([0,1]\), and 240 terms of \(-\log(1-x)\) on \([0,3/5]\),
with error below \(10^{-48}\). Integer rounding is directed
on the grid \(10^{-48}\Z\). This gives the second column of
comparisons and completes the proof of \eqref{eq:digits}.

\section{The first omitted weight at large outer exponents}\label{sec:local}
The transition in Section~\ref{sec:finite} concerns growing
sections near a fixed exponent. Here we fix the cutoff and let
\(\beta\to\infty\). We again allow arbitrary positive weights.
In this section \(K_N\) abbreviates \(K_{\lambda,N}\) on the
specified mesh.

For \(B>0\) introduce the tail sum
\begin{equation}\label{eq:Si}
 S_i(B)=\sum_{j>i}y_j(\Lambda_i/\Lambda_j)^B
       \le \int_{\Lambda_i}^\infty \Lambda_i^B x^{-B-1}\dd x
       =1/B .
\end{equation}
The inequality follows by right endpoint summation. For
\(\beta>0\), the arithmetic mean bound gives the coefficient
\(y_i+S_i(\beta)\) on the cost \(w_i b_i\). In particular
\begin{equation}\label{eq:am}
 1\le K_\lambda\le 1+1/\beta .
\end{equation}

We first fix the weights. In particular \(K_1=1\).
Write \(P_y(d,x)\) for the mean of order \(t\) with weights
\(1-y,y\), and define \(b^*_1=D^*_1=1\). Successively set
\begin{equation}\label{eq:ideal}
 D^*_n=P_{y_n}(D^*_{n-1},b^*_n),\qquad
 b^*_n=y_n^{1/(1-t)}D^*_n,\qquad n\ge2 .
\end{equation}
These equations are explicit. With \(y=y_n\),
\begin{equation}\label{eq:marginal}
 \frac{D^*_n}{D^*_{n-1}}=
 \begin{cases}
 \big((1-y)/(1-y^{1/(1-t)})\big)^{1/t},&t>0,\\
 y^{y/(1-y)},&t=0 .
 \end{cases}
\end{equation}

\begin{thm}\label{th:atom}
Suppose \(\rho=\sup_{n\ge2}y_n<1\), and fix \(0\le t<1\).
For \(\beta>1/(1-\rho)\) there is a unique extremizer
normalized by \(b_1=1\). The number \(K_\lambda\) is the
unique \(L\ge1\) satisfying
\begin{equation}\label{eq:first}
 (L-1)w_1=\sup_{\substack{b_1=1\\\cost(b)<\infty}}
              \sum_{j\ge2}w_j(D_j-Lb_j).
\end{equation}
As \(\beta\to\infty\) the fraction of cost at \(1\) tends to
one, \(b_n\to b_n^*\) for each fixed \(n\), and for each fixed
\(N\) with at least one further weight,
\begin{equation}\label{eq:omitted}
 K_\lambda-K_N
   \sim \frac{w_{N+1}}{w_1}(D^*_{N+1}-b^*_{N+1}).
\end{equation}
These conclusions also hold for finite meshes with at least
two weights.
\end{thm}

For the geometric mean, \eqref{eq:first} and \eqref{eq:omitted}
give an exact variational statement and an asymptotic answer
to \cite[\S8(3)]{ec}. The condition there, \(y_n\to0\), is
sufficient. The maximization in \eqref{eq:first} retains the
whole tail. In fact every fixed truncation has a strictly
positive error for sufficiently large \(\beta\).
For example, for equal weights,
\[
  K_\lambda-1\sim
  \begin{cases}
    2^{-\beta}/4,&t=0,\\
    2^{-\beta}/3,&t=1/2 .
  \end{cases}
\]

\begin{proof}
The arithmetic mean bound shows that
\(\EV\le\rho+1/\beta<1\) on infinite meshes.
Theorem~\ref{th:escape} gives existence and uniqueness after
normalization. In finite dimensions existence follows from
compactness. A maximizing input has \(b_1>0\), since inputs
with \(b_1=0\) have quotient at most \(\rho+1/\beta\).
In a finite section the last state at the best constant
is zero by continuity and minimality. The earlier states are
positive, so \eqref{eq:eqratio} gives uniqueness as well.
Equation~\eqref{eq:first} holds at the optimum. Its right side
is nonincreasing and finite for \(L\ge1\) by the same column
bound, and its left side increases strictly.

Fix \(n\ge2\). For either a full optimum or an optimum stopped
at some index at least \(n\), let \(L\) denote its quotient.
The sum of \(w_j(D_j-Lb_j)\) from \(j=n\) onward is nonnegative,
since we could set all those inputs to zero instead. Summing
the arithmetic mean bound only over these rows gives
\begin{equation}\label{eq:columnlocal}
 (1-\rho-1/\beta)\sum_{j\ge n}w_j b_j
 \le (y_n+1/\beta)\Lambda_n^{-\beta}
                \sum_{k<n}\lambda_k b_k .
\end{equation}
Sums stop at the relevant endpoint. By induction on \(n\),
the fixed coordinates stay bounded, and the cost from \(n\)
onward is \(O_n(w_n)\). Its output is also \(O_n(w_n)\)
by the same estimate before subtracting \(L\) times the cost.
In particular the full cost divided by \(w_1\) tends to \(1\).

Changing \(b_n\) to any \(x\ge0\) and deleting the later inputs
now gives
\[
 P_{y_n}(D_{n-1},b_n)-L b_n\ge
 P_{y_n}(D_{n-1},x)-L x-O_n(w_{n+1}/w_n)
\]
with zero error if \(n\) is the last index. Here
\(w_{n+1}/w_n\to0\), and \(L\to1\) by \eqref{eq:am}.
For \(d>0\) the unique maximizer of \(P_y(d,x)-x\) is
\(x=y^{1/(1-t)}P_y(d,x)\), by differentiation. Using subsequences
of the bounded coordinates, induction gives \eqref{eq:ideal}
for their limits, both for the full optimum and for every
fixed finite section.

At the full optimum the prefix through \(N\) contributes at
most \(K_N\) times its cost. Subtracting \(K_N\) times the
whole cost and using the bound from \(N+2\) onward gives the
upper estimate in \eqref{eq:omitted}. For the reverse, extend a
maximizer at \(N\) by \(b^*_{N+1}\) and then zeros.
The new term divided by \(w_{N+1}\), after subtracting \(K_N\)
times its cost, tends to \(D^*_{N+1}-b^*_{N+1}>0\).
Both denominators are asymptotic to \(w_1\), proving the claim.
\end{proof}

\section{An approximation uniform over the weights}\label{sec:uniform}

We now let the weights vary with \(B=\beta\). The following
quantity uses the best input for a single row and the
arithmetic mean estimate for its tail. For \(B>0\) define
\begin{align}
 \chi_i(B)&=
 \begin{cases}
 \big(\sum_{k\le i}\dfrac{\lambda_k}{\Lambda_i}
                 (\Lambda_k/\Lambda_i)^{sB}\big)^{1/s},&s>0,\\[2pt]
 \exp\big(B\sum_{k\le i}\dfrac{\lambda_k}{\Lambda_i}
                 \log(\Lambda_k/\Lambda_i)\big),&s=0 ,
 \end{cases} \notag\\
 \Pi_i&=y_i\chi_i(B)+S_i(B),\qquad \Pi=\sup_i\Pi_i .
 \label{eq:Pi}
\end{align}
Indeed, \(\chi_i(B)\) is the maximum of \(D_i\) at prefix cost
\(\Lambda_i^{1-B}\), by weighted H\"older or weighted
arithmetic--geometric mean. Equality occurs for
\(b_k\) proportional to \((\Lambda_k/\Lambda_i)^{B/(1-t)}\).
The quantities in \eqref{eq:Pi} require no optimization over
inputs. On a finite mesh the prefix factors and tail sums can
be computed in one forward and one backward pass.

\begin{thm}\label{th:uniform}
Let \(B\to\infty\), and put
\[
 L_t(B)=
 \begin{cases}(1-B^{-t})/t,&t>0,\\
               \log B,&t=0 .
 \end{cases}
\]
Uniformly over all finite or infinite positive weight sequences
and \(0\le t<1\),
\begin{equation}\label{eq:unif}
 -O(B^{-2})\ \le\ \Pi-K_\lambda\
 \le\ \frac{3 L_t(B)}{\ee B^2}+O(B^{-2}).
\end{equation}
In fact, uniformly in \(t\),
\begin{equation}\label{eq:mesherror}
 B^2\sup_\lambda\abs{K_\lambda-\Pi}
       =\frac{3}{\ee}\,L_t(B)+O(1).
\end{equation}
Consequently the largest absolute error over both weights and
orders is asymptotic to \(3\log B/(\ee B^2)\).
\end{thm}

For fixed positive order, Theorem~\ref{th:fixedt} below gives the
exact leading constant, which is of the same size as the bounded
remainder in \eqref{eq:mesherror}. The uniform formula gives
an equivalent whenever \(t\to0\), also if \(t\log B\) tends
to a positive finite limit.

\begin{lem}\label{lem:mom}
Write \(x_j=\log(\Lambda_j/\Lambda_i)\) for \(j\ge i\).
For \(m=0,1,2\) and \(B>0\),
\[
 \sum_{j>i} y_j x_j^m\ee^{-Bx_j}
 \le B^{-m-1}\int_0^\infty\sup_{u\ge v}u^m\ee^{-u}\dd v.
\]
The integral for \(m=1\) equals \(3/\ee\).
\end{lem}
\begin{proof}
Use \(y_j=1-\ee^{-(x_j-x_{j-1})}\le x_j-x_{j-1}\)
and integrate the indicated majorant on each cell in the
variable \(v=Bx\). For \(m=1\) the majorant is \(1/\ee\)
until \(1\), then \(v\ee^{-v}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uniform}]
Call row \(j\) large if \(y_j>1-1/B\). For all other
rows use the arithmetic mean bound. For a large row
use, for \(0<r<B\),
\begin{equation}\label{eq:discount}
 w_jD_j\le y_j\chi_j(B-r)
          \sum_{k\le j}(\Lambda_k/\Lambda_j)^r w_k b_k .
\end{equation}
This is the single-row maximum in \eqref{eq:Pi} at exponent
\(B-r\), after scaling by \(\Lambda_j^{-r}\).
For any column \(i\), all later large rows contribute at most
\(B^{-r}/(1-B^{-r})\) to its coefficient, since each such
step increases \(\Lambda\) by a factor greater than \(B\).
The later ordinary rows contribute at most \(S_i(B)\).

Take \(r=2\). A diagonal coefficient at most \(1-1/B\)
together with \(S_i(B)\) is at most \(1\le\Pi\).
Otherwise \(\chi_i(B-2)>1-1/B\). Logarithmic convexity and
\(\chi_i(0)=1\) give
\[
 \chi_i(B)\ge\chi_i(B-2)^{B/(B-2)}
             \ge\chi_i(B-2)-O(B^{-2}).
\]
This proves the lower bound for \(\Pi-K_\lambda\).

For the other direction consider any \(i\) with \(\Pi_i\ge1\),
which includes \(i=1\). Use a maximizing prefix with cost
\(\Lambda_i^{1-B}\) and \(D_i=\chi_i(B)\ge1-1/B\).
Set all remaining entries to \(1/B\). Their added cost relative
to the prefix is \(S_i(B-1)/B\le1/(B(B-1))\).
If \(j>i\), writing \(\delta_j=1-\ee^{-x_j}\), one has
\[
 D_j\ge D_i\big(1-\delta_j L_t(B)\big).
\]
For \(t>0\) use \(D_i\le1\) and
\((1-\delta_j(1-B^{-t}))^{1/t}\ge1-\delta_j L_t(B)\).
For \(t=0\) use \(\exp(-\delta_j\log B)\ge1-\delta_j\log B\).
The contribution beyond \(i\), in units of the prefix cost,
is therefore at least
\[
 D_i\left(S_i(B)-L_t(B)\sum_{j>i}y_j x_j\ee^{-B x_j}\right).
\]
Here we first replaced the positive coefficient
\(\ee^{-(B-1)x_j}\) by \(\ee^{-B x_j}\) and then used the
mean bound. Since \((1-D_i)S_i(B)\le B^{-2}\),
Lemma~\ref{lem:mom} proves \eqref{eq:unif}.

To prove sharpness take \(\Lambda_1=1\),
\(x_2=\log\Lambda_2=1/B\) and successive increments \(B^{-2}\)
in \(x_j=\log\Lambda_j\). Then \(\Pi=1+S_1(B)\).
At any positive trial vector \(v\) concavity and homogeneity give
\begin{equation}\label{eq:tangent}
 \val(b)\le\sum_i w_i b_i T_i,\qquad
 T_i=\sum_{j\ge i}y_j(\Lambda_i/\Lambda_j)^B
            \big(D_j(v)/v_i\big)^{1-t}.
\end{equation}
This is the tangent inequality for each finite row followed by
summation. Use \(v_1=1\) and \(v_j=3/B\) for \(j\ge2\).
Then \(T_i\le(B/3)^{1-t}(y_i+S_i(B))\le2/3\) for \(i\ge2\)
when \(B\ge3\), while \(T_1\ge1\).
Let \(l=L_t(B/3)\). For \(t>0\)
\[
 D_j(v)^{1-t}=(1-t l\delta_j)^{(1-t)/t}
       \le\exp(-(1-t)l\delta_j),
\]
with the same bound by equality at \(t=0\).
Now \(0\le L_t(B)-(1-t)l\le\log3+1\).
Using \(1-\ee^{-x}\ge x-x^2/2\) twice and
Lemma~\ref{lem:mom} with \(m=2\), we get
\[
 \Pi-K_\lambda\ge
 L_t(B)\sum_{j>1}y_j x_j\ee^{-B x_j}
       -O(B^{-2})-O((\log B)^2/B^3).
\]
The first cell contributes \(1/(\ee B^2)+O(B^{-3})\)
to this moment. The remaining sum is
\(2/(\ee B^2)+O(B^{-3})\), by right endpoint integration of
the decreasing function \(x\ee^{-Bx}\) from \(1/B\) with
step \(B^{-2}\). Replacing each step \(h\) by \(1-\ee^{-h}\)
has relative error \(O(h)\). This proves \eqref{eq:mesherror}.
\end{proof}

\begin{thm}\label{th:range}
Fix \(0\le t<1\). For every \(\theta\in[0,1]\) there is a
single infinite mesh, independent of \(\beta\), such that
\begin{equation}\label{eq:range}
 \lim_{\beta\to\infty}\beta\big(K_\lambda(t,\beta)-1\big)=\theta .
\end{equation}
The mesh may be chosen to fail \(\flex\), so its constant is
strictly below the universal value at every admissible pair
of parameters.
\end{thm}
\begin{proof}
We continue to write \(B=\beta\). By Theorem~\ref{th:uniform}
it suffices to use \(\Pi\) in place of \(K_\lambda\).
Start with \(y_1=1\). For each integer \(j\) from a sufficiently
large starting index onward, append a ratio \(1-\delta_j\)
and then \(m\) copies of \(1/j\). Here \(m\ge1\) is fixed.
Given \(d\ge0\), set
\[
 \delta_j=
 \begin{cases}
 \ee^{-j^2},&d=0,\\
 td/j,&d>0,\ t>0,\\
 d/(2j^2\log j),&d>0,\ t=0 .
 \end{cases}
\]
Take \(j\) large enough that \(\delta_j<1/2\).
Let \(i=i(j)\) index the ratio \(1-\delta_j\) and put
\(x=B/j\). The rows after the next such ratio, including
that ratio, contribute at most \((1+1/B)2^{-B}\) to \(S_i(B)\).
Thus
\begin{equation}\label{eq:runs}
 B S_i(B)=x\sum_{r=1}^m(1-1/j)^{rB}+O(B2^{-B}).
\end{equation}
The leading term is bounded by
\(F_m(x)=x\sum_{r=1}^m\ee^{-rx}\).
It converges to \(F_m(x_0)\) when \(B\to\infty\) and
\(x\to x_0\in(0,\infty)\).

For \(s>0\) the prefix gives
\(\chi_i(B)^s=1-\delta_j+O(\delta_j^{1+sB})\). For \(s=0\),
\eqref{eq:logprefix} gives
\(\log\chi_i(B)=B\delta_j(\log\delta_j+O(1))\).
Consequently, along these same sequences,
\[
 B(1-y_i\chi_i(B))\ \longrightarrow\
 d\,g_t(x_0),\qquad
 g_t(x)=\begin{cases}x,&t>0,\\x^2,&t=0.\end{cases}
\]
The small rows have \(\Pi_i<1\), and the first row gives
\(1+O(2^{-B})\). Since \(F_m\) vanishes at zero and infinity,
and \(j\) can be chosen with \(B/j\to x_0\) for every positive
\(x_0\), the limit in \eqref{eq:range} is
\[
 \sup_{x>0}\{F_m(x)-d\,g_t(x)\}.
\]
This is continuous in \(d\ge0\), by restricting first to
compact intervals and bounding the positive part outside by
\(F_m\). It tends to zero as \(d\to\infty\).
At \(d=0\) the values increase to \(1\) as \(m\to\infty\),
since \(F_m(x)\uparrow x/(\ee^x-1)\). This gives every
\(0<\theta<1\), including \(1/\ee\) at \(m=1,d=0\).

For \(\theta=0\) take \(y_n=1/2\) for \(n\ge2\) and use
Theorem~\ref{th:atom}. For \(\theta=1\) take \(d=0\) and
\(m=\lfloor\sqrt j\rfloor\) in the \(j\)-th run.
At \(j=\lfloor B^{3/2}\rfloor\) the sum in \eqref{eq:runs}
multiplied by \(x\) tends to \(1\), by the geometric series
formula, while \(B(1-y_i\chi_i(B))\to0\).
Use \eqref{eq:am} for the reverse bound.
All these meshes have bounded sums on runs of small ratios.
\end{proof}

\section{The sharp error at positive order}\label{sec:sharp}

\begin{thm}\label{th:fixedt}
For each fixed \(0<t<1\),
\begin{align}
 \lim_{B\to\infty}B^2\sup_\lambda\abs{K_\lambda(t,B)-\Pi}
 &=\frac{1-t}{t}\max_{0\le d\le1}
       \big\{C(d)+t A(d)^2\big\},\label{eq:sharp}\\
 A(d)&=(1+d)\ee^{-d},\qquad
 C(d)=(1+d+d^2)\ee^{-d}.\notag
\end{align}
For \(t\ge1/2\) the maximizer is \(d=0\). For \(0<t<1/2\)
it is the unique solution in \((0,1)\) of
\(1-d=2t(1+d)\ee^{-d}\).
\end{thm}

\begin{proof}
In \eqref{eq:discount} take \(r=3\). At a large row
\(i\), writing \(\delta=1-y_i\le1/B\), we have
\[
 0\le \chi_i(B-r)^s-y_i\le\delta^{1+s(B-r)}.
\]
Since \(s>0\) is fixed, replacing \(\chi_i(B-r)\) by
\(\chi_i(B)\) there has error smaller than every inverse
power of \(B\). The column estimate proves
\(K_\lambda-\Pi\le O_t(B^{-3})\).

For the opposite sign fix \(i\) with \(\Pi_i\ge1\). Then
\(\delta=1-y_i\le1/B\). Write \(x_j=\log(\Lambda_j/\Lambda_i)\)
and put
\[
 A=B S_i(B),\qquad
 C=B^2\sum_{j>i}y_j x_j\ee^{-B x_j}.
\]
Since \(y_i\chi_i(B)=(1-\delta)^{1/t}+o_t(B^{-3})\),
we have \(B\delta\le t A+O_t(B^{-1})\).
After a maximizing prefix for row \(i\), take all later
entries zero. Then \(D_j=D_i\exp(-x_j/t)\) for \(j>i\).
It follows that
\begin{align}
 K_\lambda&\ge\chi_i(B)\big(y_i+S_i(B+1/s)\big),\label{eq:zerotail}\\
 B^2(\Pi_i-K_\lambda)
 &\le (C+t A^2)/s+O_t(B^{-1}).\label{eq:AC}
\end{align}
Indeed \(1-\chi_i(B)=\delta/s+O_t(B^{-2})\), and
\(S_i(B)-S_i(B+1/s)\le C/(sB^2)\).

To optimize \eqref{eq:AC}, use
\(tA^2=\max_{0\le z\le1}(2tzA-tz^2)\) since \(0\le A\le1\).
The cell comparison of Lemma~\ref{lem:mom} gives, at
\(d=(1-2tz)_+\),
\[
 C+2tzA\le\int_0^\infty\sup_{u\ge v}
             (u+2tz)\ee^{-u}\dd v=C(d)+2tz A(d).
\]
Indeed the maximizing \(u\) is \(\max\{d,v\}\).
Subtracting \(tz^2\) gives the desired upper bound.

For the matching example fix \(d\in[0,1]\). Take
\(\Lambda_2=1\) and \(\Lambda_1=\delta\), where
\[
 \delta=t A(d)/B-B^{-3/2}>0
\]
for large \(B\). After index \(2\) take a first logarithmic
step \(d/B\), omitted if \(d=0\), and then steps \(B^{-2}\)
to infinity. For \(i=2\) the corresponding moments satisfy
\(A=A(d)+O(B^{-1})\) and \(C=C(d)+O(B^{-1})\).
The first step gives \(d\ee^{-d}\) and \(d^2\ee^{-d}\)
up to \(O(B^{-1})\). The remaining right endpoint sums
approximate the integrals of \(\ee^{-v}\) and \(v\ee^{-v}\)
from \(d\) onward with step \(1/B\), with that same error
by bounded variation. Consequently
\[
 \Pi_2=1+B^{-3/2}/t+O_t(B^{-2}) .
\]
The first row gives \(1+O(\delta^B)\), and the later rows
give at most \(2/B\), so \(\Pi=\Pi_2\).

To bound all competing inputs, apply \eqref{eq:tangent} at
\(v_1=\delta^{B/2}\), \(v_2=1\), and \(v_j=3/B\) thereafter.
We have \(T_1\le1+(1+1/B)\delta^{B(1+t)/2}\) and
\(T_i\le 2/3\) for \(i\ge3\). For \(x_j=\log\Lambda_j\),
\(j\ge2\),
\[
 D_j(v)^{1-t}
 =\big[\ee^{-x_j}(y_2+\delta^{1+tB/2})
            +(1-\ee^{-x_j})(3/B)^t\big]^{1/s}.
\]
For \(0\le x_j\le1\) the bracket is bounded away from zero.
Its \(1/s\)-power differs from \(y_2^{1/s}\ee^{-x_j/s}\)
by \(O_t(\delta^{1+tB/2}+x_j B^{-t})\).
At \(x_j>1\) the total coefficient is
\(O(\ee^{-B/2}/B)\) by \eqref{eq:Si} with \(B/2\).
Thus Lemma~\ref{lem:mom} yields
\[
 T_2=\chi_2(B)\big(y_2+S_2(B+1/s)\big)+o_t(B^{-2}).
\]
This exceeds the other column bounds for large \(B\).
Equation~\eqref{eq:zerotail} is therefore sharp up to
\(o_t(B^{-2})\) on this mesh. Expanding
\(1-\ee^{-x_j/s}=x_j/s+O_t(x_j^2)\) and using the second
moment bound now gives
\[
 B^2(\Pi-K_\lambda)\longrightarrow
          \big(C(d)+t A(d)^2\big)/s .
\]
Finally, the derivative of the expression being maximized is
\(d\ee^{-d}(1-d-2t(1+d)\ee^{-d})\). The last factor decreases
strictly on \([0,1]\), proving the description of the optimizer.
\end{proof}

\section*{Computational checks}
The ancillary files contain seven programs for the uniform mesh,
eight for arbitrary meshes and one for the change of coordinates
between the two recursions. The command
\texttt{python3 -B anc/verify.py} compares all sixteen outputs
with their accompanying logs. The rational bounds in
Example~\ref{ex:term} and Section~\ref{sec:cert} use integer
arithmetic. The floating-point tests illustrate the formulas.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research program and selected the problems on extremal weights and the discrete Hardy threshold.

ChatGPT and Codex assisted with the proofs, literature searches, design and execution of the numerical checks and preparation of the manuscript. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this work for AI training or fine-tuning.

\end{document}